\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.13in,vmargin=1.03in]{geometry}
\usepackage{enumitem}
\usepackage[unicode,colorlinks=true,allcolors=black]{hyperref}
\hypersetup{pdftitle={Vacancy percolation at the critical points of the planar Blume–Capel model: an explicit first-order range, a trichotomy and openness},
 pdfauthor={Yan Ru Pei},pdfkeywords={Blume-Capel model, vacancy percolation, first-order phase transition, dilute random-cluster model, crossing estimates, tricritical point}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\bc}{\beta_{\mathrm c}}
\newcommand{\pc}{p_{\mathrm c}}
\newcommand{\ord}{\preceq}
\newcommand{\occ}{\mathrm{occ}}
\newcommand{\nn}{\mathrm{nn}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\Mc}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\cN}{\mathcal N}
\newcommand{\cT}{\mathcal T}
\newcommand{\cK}{\mathcal K}
\newcommand{\Du}{D_{\mathrm u}}
\newcommand{\Iu}{I_{\mathrm u}}
\newcommand{\Dc}{\Delta_{\mathrm u}}
\newcommand{\cs}{c_{*}}
\newcommand{\css}{c_{**}}
\newcommand{\conn}[1]{\xleftrightarrow{\;#1\;}}
\newcommand{\Hyp}{\textup{(U)}}
\title{Vacancy percolation at the critical points of the planar\\Blume--Capel model: an explicit first-order range,\\a trichotomy and openness}
\author{Yan Ru Pei\\{\small Independent researcher, USA}}
\date{December 3, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24792388}{DOI 10.5281/zenodo.24792388}}}
\begin{document}
\maketitle
\begin{abstract}
For the nearest-neighbour Blume--Capel model on \(\Z^2\), Gunaratnam, Krachun
and Panagiotis asked whether the plus magnetization vanishes at the critical
point exactly when the zero spins (vacancies) fail to percolate, in the
\(\ell^\infty\) sense, under the free state. We prove the first direction at
every continuous critical point, with a power-law bound on vacancy arms. For
the converse we give an explicit range: whenever the critical inverse
temperature is at least \(5.79\), in particular for every crystal field
\(\Delta\le-14.36\), the critical point is first-order and the free state has an
infinite nearest-neighbour cluster of vacancies. At every first-order critical
point exactly one of three alternatives holds: the vacancies percolate, the
occupied sites percolate, or neither does and both kinds of circuits occur in
every annulus with a universal positive probability. The first two
alternatives have one-scale criteria, and a bridge expansion gives a
susceptibility criterion for the first. On the part of the first-order line
where the free correlation length stays locally bounded, the free random-cluster
measure varies continuously and both percolating alternatives are open conditions. This part
is open and dense in the first-order set and contains the explicit range. It
is the whole first-order set if a renormalization constant of Gunaratnam,
Krachun and Panagiotis is locally bounded. Hence vacancy percolation can fail
along this part, moving out from the explicit range, only at a critical point
of the third kind. Closedness of the vacancy-percolating set is equivalent to
the full answer.
\end{abstract}

\tableofcontents

\section{Introduction and main results}\label{sec:intro}

\subsection{The model and the question}

Each site \(x\in\Z^2\) carries a spin \(\sigma_x\in\{-1,0,1\}\); the value
\(0\) is a \emph{vacancy}, and \(x\) is \emph{occupied} if \(\sigma_x\neq0\).
We use the zero-magnetic-field Gibbs weight with exponent
\[
  \beta\sum_{\langle x,y\rangle}\sigma_x\sigma_y+\Delta\sum_x\sigma_x^2 ,
\]
where the first sum runs over unordered nearest-neighbour pairs. Write
\(\mu^+_{\beta,\Delta}\) and \(\mu^0_{\beta,\Delta}\) for the infinite-volume
plus and free (zero-boundary) states \cite{gkp}, and
\[
  \bc(\Delta)=\inf\{\beta\ge0:\mu^+_{\beta,\Delta}(\sigma_0)>0\}
\]
\cite[Definition~3.2]{gkp}. The \emph{critical point} at field \(\Delta\) is
\(X(\Delta):=(\bc(\Delta),\Delta)\), and \(m_+:=\mu^+_{X(\Delta)}(\sigma_0)\).
It is \emph{first-order} if \(m_+>0\) and \emph{continuous} if \(m_+=0\). Let
\[
  D:=\{\Delta\in\R:\ m_+>0\text{ at }X(\Delta)\}
\]
be the first-order set. Gunaratnam, Krachun and Panagiotis (GKP) proved that
\(\bc\) is continuous and nonincreasing \cite[Theorem~1.1]{gkp}, that \(D\) is
open \cite[Theorem~1.4 (TriCrit)]{gkp}, that \(D\subset(-\infty,-\log4)\)
\cite[Theorem~1.2]{gkp} and that \(D\) contains points of the low-temperature
coexistence curve \cite[\S3.4]{gkp}; so a tricritical point exists. The curve
\(\bc\) is strictly decreasing, with two-sided local slope bounds
\cite[Theorem~1]{pei-curve}.

Two sites are \emph{\(*\)-adjacent} if their \(\ell^\infty\) distance is one
and \emph{nearest neighbours} (nn) if their \(\ell^1\) distance is one. The
zeros \emph{\(*\)-percolate} under a measure if almost surely some infinite
\(*\)-connected set of sites carries only zero spins. GKP proved that, at
\(X(\Delta)\), \(m_+=0\) if and only if the nn-clusters of \(\{0,-1\}\) spins
are all finite under \(\mu^0\) \cite[Theorem~1.4 (Perc)]{gkp}. They then asked
\cite[p.~5]{gkp} whether the same holds for the vacancies alone:

\begin{quote}
\textbf{Question (GKP).} In \(d=2\), is it true for every \(\Delta\) that
\(m_+=0\) at \(X(\Delta)\) if and only if the zeros do not \(*\)-percolate
under \(\mu^0_{X(\Delta)}\)?
\end{quote}

The question asks whether the order of the transition can be read off the
geometry of the random environment of vacancies seen by the Ising spins.
Physically, the vacancies are expected to percolate along the first-order
segment and to be critical at the tricritical point; this is supported by
simulations \cite{dgb05,jeon26}. We answer the first direction at every
continuous point, the second on an explicit half-line, and reduce the
second direction along the first-order line to excluding a single kind of
critical point.

Throughout, \(\Lambda_n=[-n,n]^2\cap\Z^2\) and \(\partial\Lambda_n=\{x:\|x\|_\infty=n\}\)
is its inner vertex boundary. We write \(A\conn{0,*}B\) for a \(*\)-path of
zero spins from \(A\) to \(B\), and \(A\conn{\occ}B\) for a nearest-neighbour
path of occupied sites. At a critical point put
\[
  a_s:=\mu^0\big(\Lambda_s\conn{\occ}\partial\Lambda_{2s}\big),\qquad
  b_s:=\mu^0\big(\Lambda_s\conn{0,*}\partial\Lambda_{2s}\big).
\]

\subsection{Continuous critical points}

\begin{theorem}[Continuous points]\label{thm:cont}
Let \(\Delta\in\R\) with \(m_+=0\) at \(X(\Delta)\). There are \(C,\alpha>0\)
such that, for \(1\le r<R\),
\[
  \mu^0_{X(\Delta)}\big(\Lambda_r\conn{0,*}\partial\Lambda_R\big)\le C(r/R)^\alpha .
\]
In particular there is almost surely no infinite \(*\)-connected set of zero
spins.
\end{theorem}

This includes every boundary point of \(D\). The proof (Section~\ref{sec:cont})
is a direct consequence of GKP's uniform crossing estimate at continuous points
\cite[(6.1) and Propositions~6.16--6.17]{gkp}: occupied FK circuits block vacancy
\(*\)-paths.

\subsection{An explicit first-order range}

Let
\begin{gather*}
  \ell(\beta):=6e^{-\beta/2}+2e^{-3\beta/2},\qquad
  \theta(\beta):=3\ell(\beta)=18e^{-\beta/2}+6e^{-3\beta/2},\\
  \epsilon(\beta):=\sum_{\pi\ \text{non-constant}}e^{-\beta k(\pi)},
\end{gather*}
where \(\pi=(\pi_{00},\pi_{10},\pi_{01},\pi_{11})\in\{-1,0,1\}^4\) is a spin
pattern on the unit square \(\{0,1\}^2\) and
\(k(\pi):=\frac14\sum(\pi_x-\pi_y)^2\), the sum running over the four edges of the
square. The function \(\theta\) is decreasing, \(\theta(5.79)=0.99640<1\), and
\(\theta(\beta)=1\) at \(\beta=5.7828\).

\begin{theorem}[Explicit range]\label{thm:explicit}
Let \(\Delta\in\R\) be such that \(\theta(\bc(\Delta))<1\) (for instance
\(\bc(\Delta)\ge5.79\)). Then:
\begin{enumerate}[label=(\alph*)]
\item the critical point \(X(\Delta)\) is first-order: \(m_+>0\);
\item under \(\mu^0=\mu^0_{X(\Delta)}\) there is almost surely an infinite
nearest-neighbour cluster of zeros; for every \(R\ge1\),
\[
  \mu^0\big(\text{some site of }\Lambda_{2R+1}\text{ is joined to infinity by an
  nn-path of zeros}\big)\ge1-\delta_R,
\]
with
\(\delta_R:=\frac{4\epsilon}{3}\big[8(R+1)\theta^{R-1}+\sum_{n\ge2R}n\theta^{n-1}\big]\)
evaluated at \(\bc(\Delta)\);
\item the hypothesis holds for every
\(\Delta<-\log16-2\log(2\cosh5.79)=-14.3526\ldots\), in particular for all
\(\Delta\le-14.36\).
\end{enumerate}
\end{theorem}

So the second direction of the Question holds on the explicit half-line
\(\Delta\le-14.36\), and more generally wherever \(\bc(\Delta)\ge5.79\), in the
stronger nearest-neighbour form. The rate of \(\delta_R\) is
\(|\log\theta(\bc)|\), only \(0.0036\) at \(\bc=5.79\): \(\delta_R\approx0.87\)
at \(R=3000\) and \(\approx1.1\cdot10^{-3}\) at \(R=5000\). Part~(c) rests on an
elementary lower bound on the critical curve (Proposition~\ref{prop:energy}):
if \(16e^\Delta(2\cosh\beta)^2<1\) then \(\mu^+_{\beta,\Delta}(\sigma_0)=0\).
The proof of (a)--(b) (Section~\ref{sec:explicit}) is a Peierls argument on
\(2\times2\) plaquettes, using the chessboard estimate of Biskup \cite{biskup}
uniformly in \(\Delta\) and approaching \(X(\Delta)\) from the disordered side.
A Pirogov--Sinai argument gives the same conclusion, with an exponential rate,
on a non-explicit tail (Proposition~\ref{prop:ps}).

\subsection{Structure at every first-order point}

Let \(M:=12\,800\). Let \(\psi_4\) be the universal homeomorphism of
\([0,1]\) in the crossing theorem of K\"ohler-Schindler and Tassion
\cite[Theorem~1]{kst} for aspect ratio \(\rho=4\) (see \ref{in:kst} below), and
\[
  \cs:=\psi_4\big(1/(16M)\big)^4,\qquad
  \css:=\big(1-\psi_4^{-1}(1-1/(16M))\big)^4 .
\]
Both are positive and do not depend on \(\beta\) or \(\Delta\). Write
\(\tau(x,y):=\mu^0(\sigma_x\sigma_y)\). The \emph{mass} of the free state is
\[
  m:=\inf_{n\ge1}\Big(-\tfrac1n\log\tau(0,ne_1)\Big)\in[0,\infty),
\]
and for \(m>0\) let \(s_0(m)\) be the least integer \(s_0\ge1\) such that
\(M^2\cdot625\cdot t^4e^{-6mt}\le1/8\) for all real \(t\ge s_0\). It is
nonincreasing in \(m\).

\begin{theorem}[Trichotomy]\label{thm:tri}
Let \((\beta,\Delta)\) be a first-order critical point, \(0<m'\le m\) its mass or
any positive lower bound for it, and \(s_0:=s_0(m')\). Under \(\mu^0\) exactly
one of the following holds.
\begin{itemize}[leftmargin=3.2em]
\item[\textup{(P)}] The zeros have an infinite \(*\)-cluster a.s. Equivalently
\(a_s\to0\). Equivalently \(a_s<1/(4M)\) for one \(s\ge s_0\).
\item[\textup{(N1)}] The occupied sites have an infinite nn-cluster a.s.
Equivalently \(b_s\to0\). Equivalently \(b_s<1/(4M)\) for one \(s\ge s_0\).
\item[\textup{(N2)}] Neither the occupied sites (nn) nor the zeros (\(*\))
percolate. Equivalently \(a_s\ge1/(4M)\) and \(b_s\ge1/(4M)\) for all \(s\ge s_0\).
In this case, for every even \(s\ge s_0\), the annulus
\(\Lambda_{2s}\setminus\Lambda_{s-1}\) contains an occupied nn-circuit around the
origin with probability at least \(\cs\) and a \(*\)-circuit of zeros around the
origin with probability at least \(\css\); a.s. infinitely many disjoint circuits
of each kind surround the origin.
\end{itemize}
Alternative \textup{(N)} of Theorem~\ref{thm:dich} is \textup{(N1)}\(\,\cup\,\)\textup{(N2)}.
\end{theorem}

So at a first-order point the answer to the Question is yes exactly in case
(P), and each of (P) and (N1) can be certified at a single scale whose size
depends only on a lower bound for the mass. Theorem~\ref{thm:dich} in
Section~\ref{sec:structure} records the finer structure behind it: neither spin
sign \(*\)-percolates, occupied and vacant infinite clusters never coexist, and
in case (N) all but finitely many of the occupied circuits around the origin
carry both signs and are long.

\begin{theorem}[Bridge expansion]\label{thm:bridge}
Let \((\beta,\Delta)\) be arbitrary. Put \(\rho:=\mu^0(\sigma_0^2)\),
\(\chi:=\sum_x\tau(0,x)\in(0,\infty]\),
\(\kappa:=e^{-\beta}/(1-(1-e^{-\beta})\rho)\in(e^{-\beta},1)\), and let
\(G(u,v)\) be the \(\mu^0\)-probability that \(u\) and \(v\) are occupied and
joined by an occupied nn-path.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Chain bound.)} For all \(u,v\in\Z^2\),
\[
  G(u,v)\le\sum_{k\ge0}\kappa^k\sum\tau(u,x_1)\tau(y_1,x_2)\cdots\tau(y_{k-1},x_k)\tau(y_k,v),
\]
the inner sum running over \(x_1,y_1,\dots,x_k,y_k\in\Z^2\) with \(x_i\sim y_i\)
nearest neighbours (for \(k=0\) the term is \(\tau(u,v)\)).
\item If \(2\kappa(\chi+\rho)<1\), then
\(\mu^0(|C^\occ_0|;\sigma_0\neq0)=\sum_vG(0,v)\le\chi/(1-2\kappa(\chi+\rho))<\infty\),
where \(C^\occ_0\) is the occupied nn-cluster of the origin. (Since \(\rho\le\chi\),
the condition \(4\kappa\chi<1\) suffices; so does \(\chi<1/(1+3e^{-\beta})\).)
\item If \(2\kappa(\chi+\rho)<1\) and \(\tau(0,x)\le Ce^{-m\|x\|_\infty}\) for some
\(C,m>0\), then there are \(C',\delta>0\) with \(G(0,v)\le C'e^{-\delta\|v\|_\infty}\),
the arm probabilities \(a_s\) tend to zero exponentially fast, and almost surely
the zeros have an infinite \(*\)-cluster under \(\mu^0\).
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:bridge}
At a first-order critical point with \(2\kappa(\chi+\rho)<1\) the answer to the
Question is yes, with exponentially small occupied clusters.
\end{corollary}

An occupied cluster is a tree-like chain of FK clusters linked by
\emph{bridges}, closed edges between occupied sites of different FK clusters;
a site next to a given FK cluster pays \(e^{-\beta}\) per closed edge to be
occupied. The criterion says that the mean number of bridges leaving an FK
cluster, times the mean size of the cluster behind a bridge, is below one.

\subsection{Along the first-order line}

For \(\Delta\in D\) say that \(\Delta\in\cP\), \(\cN_1\) or \(\cN_2\) according to
which alternative of Theorem~\ref{thm:tri} holds at \(X(\Delta)\). Write
\(m(\Delta)\) for the mass at \(X(\Delta)\).

\begin{definition}\label{def:Du}
A point \(\Delta_0\in D\) is \emph{uniformly first-order} if \(m\) is bounded
away from \(0\) on a neighbourhood of \(\Delta_0\). Let \(\Du\) be the set of such
points; it is open by definition. Let \(\cT:=\{\Delta:\theta(\bc(\Delta))<1\}\).
\end{definition}

\begin{quote}
\textbf{Hypothesis \Hyp\ (uniform renormalization).} For every
\(\Delta_0\in D\) there are \(\varepsilon>0\) and \(C<\infty\) such that the first
inequality of \cite[Lemma~6.4]{gkp} holds with this \(C\) at every critical point
\(X(\Delta)\), \(|\Delta-\Delta_0|<\varepsilon\).
\end{quote}

GKP state their Lemma~6.4 with a constant \(C=C(p,a)\). Hypothesis \Hyp\ is not
a stated theorem; Appendix~\ref{app:U} traces the constant and explains why we
keep \Hyp\ as an explicit hypothesis. It is used \emph{only} in
Proposition~\ref{prop:Du}(d) and in statements that say so.

\begin{proposition}[The uniformly first-order set]\label{prop:Du}
\begin{enumerate}[label=(\alph*)]
\item \(\Delta\mapsto m(\Delta)\) is upper semicontinuous on \(\R\), and
\(D=\{\Delta:m(\Delta)>0\}\). For every \(\varepsilon>0\) the set
\(K_\varepsilon:=\{m\ge\varepsilon\}\) is closed in \(\R\) and contained in \(D\).
\item \(\Du=\bigcup_{\varepsilon>0}\operatorname{int}K_\varepsilon\) is open and dense
in \(D\). Its complement in \(D\) is relatively closed and nowhere dense.
(Density uses that \(D\) is open, which is GKP's Theorem~1.4 (TriCrit); see
Remark~\ref{rem:tricrit}.)
\item \(\cT=(-\infty,\Delta_\cT)\) with \(\Delta_\cT\ge-14.3526\),
\(\cT\subset\Du\cap\cP\), and \(m(\Delta)\ge\frac12|\log\theta(\bc(\Delta))|\) on
\(\cT\).
\item Under Hypothesis \Hyp, \(\Du=D\).
\end{enumerate}
\end{proposition}

\begin{theorem}[Openness]\label{thm:open}
\(\cP\cap\Du\) and \(\cN_1\cap\Du\) are open subsets of \(\R\). \(\cN_2\cap\Du\)
is relatively closed in \(\Du\).
\end{theorem}

The proof rests on continuity of the free state along the first-order line
(Theorem~\ref{thm:cont-free}): on \(\Du\) the map \(\Delta\mapsto\varphi^0_{X(\Delta)}[A]\)
is continuous for every local event \(A\) of the dilute random-cluster configuration
\((\psi,\omega)\), by a two-sided finite-volume approximation of the free measure
(Lemma~\ref{lem:fv}). Off the critical curve the free state is not continuous:
it jumps to the wired state as \(\beta\downarrow\bc(\Delta)\) at a first-order
point.

Let \(I=(-\infty,\Delta_1)\) be the connected component of \(D\) that contains
\(\cT\), and \(\Iu=(-\infty,\Dc)\) the component of \(\Du\) that contains \(\cT\).
So \(\Delta_\cT\le\Dc\le\Delta_1\le-\log4\), and \(\Dc=\Delta_1\) under \Hyp. Let
\[
  \Delta_*:=\sup\{\Delta\le\Dc:(-\infty,\Delta)\subset\cP\}\ \ge\ \Delta_\cT .
\]

\begin{corollary}[Continuation alternative]\label{cor:cont}
Exactly one of the following holds.
\begin{enumerate}[label=(\roman*)]
\item \(\Delta_*=\Dc\): the zeros \(*\)-percolate under \(\mu^0\) at every
first-order critical point with \(\Delta<\Dc\).
\item \(\Delta_*<\Dc\). Then \(X(\Delta_*)\) is a first-order critical point of
type \textup{(N2)}, and:
\begin{itemize}
\item for every even \(s\ge s_0(m(\Delta_*))\), the annulus
\(\Lambda_{2s}\setminus\Lambda_{s-1}\) contains an occupied nn-circuit with
\(\mu^0_{X(\Delta_*)}\)-probability at least \(\cs\) and a \(*\)-circuit of
zeros with probability at least \(\css\); neither occupied sites nor zeros
percolate;
\item the zeros \(*\)-percolate at \(X(\Delta)\) for every \(\Delta<\Delta_*\), and
in the free state at every \((\beta,\Delta)\) with \(\Delta<\Delta_*\),
\(\beta\le\bc(\Delta)\); the occupied sites do not percolate at any
\((\beta,\Delta_*)\) with \(\beta<\bc(\Delta_*)\);
\item with \(L(\Delta):=\min\{s\ge s_0(m_0):a_s(\Delta)<1/(8M)\}\) and \(m_0\) a lower
bound for \(m\) near \(\Delta_*\), \(L(\Delta)\to\infty\) as \(\Delta\uparrow\Delta_*\);
\item \(\bc(\Delta_*)\le5.7828\) and \(2\kappa(\chi+\rho)\ge1\) at \(X(\Delta_*)\).
\end{itemize}
\end{enumerate}
No point of type \textup{(N1)} lies in \(\Iu\) unless a point of type
\textup{(N2)} lies to its left in \(\Iu\).
\end{corollary}

\subsection{Bearing on the Question, and what remains open}\label{sec:bearing}

\emph{First direction.} Theorem~\ref{thm:cont} answers it: at every continuous
critical point the zeros do not \(*\)-percolate, with a power-law arm bound.

\emph{Second direction.} It holds on the explicit half-line \(\cT\supset(-\infty,-14.3526)\)
(Theorem~\ref{thm:explicit}). At each first-order point it is equivalent to
excluding (N1) and (N2), and it follows from the one-scale bound
\(a_s<1/(4M)\) or from the bridge criterion. Along the first-order component,
Corollary~\ref{cor:cont} shows that a failure cannot occur by a jump: moving
right from \(\cT\) inside \(\Iu\), it must begin at a point of type (N2), where
both occupied sites and zeros have circuits at all scales and neither
percolates. Proposition~\ref{prop:closed} shows that, on any interval of \(\Du\)
meeting \(\cP\), relative closedness of \(\cP\) is \emph{equivalent} to the
second direction there. The target thus reduces to:

\begin{quote}
\textbf{Missing lemma (ML).} No first-order critical point of the planar
Blume--Capel model is of type \textup{(N2)}: there is no first-order point at
which, under \(\mu^0\), \(a_s\ge1/51\,200\) and \(b_s\ge1/51\,200\) for all large \(s\).
\end{quote}

(ML) implies that the zeros \(*\)-percolate at every first-order point of
\(\Iu\), and of \(I\) under \Hyp; conversely the target on \(\Iu\) implies (ML) on
\(\Iu\). It suffices to exclude (N2) at the first exit point \(\Delta_*\) of
Corollary~\ref{cor:cont}(ii).

Three things remain open: (ML); Hypothesis \Hyp, needed only to know that the
continuation reaches the end \(\Delta_1\) of the first-order component; and
whether \(D\) is an interval, which is GKP's uniqueness of the tricritical point
(Proposition~\ref{prop:topD}). No explicit \(\Delta\) beyond \(\cT\) is added to
the range where the second direction is proved: the neighbourhoods in
Theorem~\ref{thm:open} come from continuity and compactness, not from explicit
constants.

\emph{Obstructions.} Section~\ref{sec:obstr} shows that (ML) cannot follow from
the soft properties of the free state alone. An i.i.d.\ three-colour field
satisfies every structural input of Theorems~\ref{thm:tri}, \ref{thm:open} and
Corollary~\ref{cor:cont}, and its vacancy-percolating set is open and not
closed, with a single (N2) point (Proposition~\ref{prop:iid-family}). Occupied
circuits do not act as a boundary condition comparable to free or plus, so
GKP's circuit-conditioning proof of (Perc) does not adapt
(Proposition~\ref{prop:soft}). The only inputs currently available that see the
Blume--Capel structure are quantitative: the bridge expansion and the Peierls
bound.

\subsection{Related work and organization}

The dilute random-cluster representation is due to Graham and Grimmett
\cite{gg}, who also discussed a proposed vacancy-percolation phase diagram with
nearest-neighbour vacancy connectivity \cite[\S9]{gg}; their phase regions do not
address GKP's critical free-state equivalence. Deng, Guo and Bl\"ote studied
vacancy clusters at the tricritical point numerically \cite{dgb05}, and Jeon et
al.\ report vacancy percolation at tricriticality in a study of cluster dynamics
\cite{jeon26}. All our inputs about the model are from \cite{gkp}; the crossing
theorem of K\"ohler-Schindler and Tassion \cite{kst}, the non-coexistence theorem
of Georgii, H\"aggstr\"om and Maes \cite{ghm}, Biskup's chessboard estimate
\cite{biskup}, and Pirogov--Sinai theory as presented by Friedli and Velenik
\cite{fv} are used where indicated. Theorem~\ref{thm:cont} and the one-scale test
(Proposition~\ref{prop:onescale}) are short deductions from these.

Section~\ref{sec:setting} fixes conventions and lists the external inputs with
locators. Section~\ref{sec:cont} proves Theorem~\ref{thm:cont} and the one-scale
test. Section~\ref{sec:structure} proves the structure theorems at first-order
points, including Theorem~\ref{thm:tri}. Section~\ref{sec:line} treats the
first-order line: continuity, Proposition~\ref{prop:Du}, Theorem~\ref{thm:open},
Corollary~\ref{cor:cont}, and the topology of \(D\). Section~\ref{sec:explicit}
proves Theorem~\ref{thm:explicit}, Section~\ref{sec:bridge} the bridge expansion,
and Section~\ref{sec:obstr} the obstructions. Appendix~\ref{app:U} contains the
conditional part of Proposition~\ref{prop:Du} and the status of \Hyp;
Appendix~\ref{app:energy} the lower bound on \(\bc\).

\section{Setting and external inputs}\label{sec:setting}

\subsection{Conventions}

Spins are ordered by \(-1<0<1\). The occupation field is \(\psi_x=\sigma_x^2\).
We use the dilute random-cluster (FK) coordinates
\[
  p=1-e^{-2\beta},\qquad a=\frac{e^\Delta}{1+e^\Delta},\qquad r=\sqrt{1-p}=e^{-\beta},
  \qquad\lambda=\frac{a}{1-a}=e^\Delta .
\]
A configuration is \(\theta=(\psi,\omega)\): \(\psi\in\{0,1\}^V\) and
\(\omega\in\{0,1\}^{E_\psi}\), where \(E_\psi\) is the set of edges with both
endpoints occupied. For a finite \(\Lambda\subset\Z^2\) with free boundary
condition the weight is \cite[Definition~2.1, (2.1)]{gkp}
\begin{equation}\label{eq:weight}
  \prod_{x\in\Lambda}\lambda^{\psi_x}\prod_{e\in E_\psi}\Big(\frac{p}{1-p}\Big)^{\omega_e}
  r^{|E_\psi|}\,2^{k(\theta)},
\end{equation}
\(k(\theta)\) being the number of clusters of the graph \((V_\psi,\omega)\), isolated
occupied sites included. We write \(\varphi^\xi_\Lambda\) for the measure with
boundary condition \(\xi\), \(\varphi^0\) for the infinite-volume free measure,
\(\Psi^0\) for its vertex marginal (the law of \(\psi\) under \(\mu^0\)), and
\(\cK_x\) for the FK cluster of \(x\) (empty if \(\psi_x=0\)). We write
\(\tau(x,y)=\varphi^0[x\leftrightarrow y]=\mu^0(\sigma_x\sigma_y)\); thus
\(\tau(x,x)=\rho=\mu^0(\sigma_0^2)\). We write \(\partial^\ext\Lambda_n=\{x:\|x\|_\infty=n+1\}\)
for the exterior boundary used by GKP. At critical points we use the subscript
\(\Delta\): \(\mu^0_\Delta=\mu^0_{X(\Delta)}\), \(\varphi^0_\Delta\), \(\Psi^0_\Delta\),
\(\tau_\Delta\), \(a_s(\Delta)\), \(b_s(\Delta)\).

\subsection{Inputs}

All locators refer to arXiv:2210.13394v3 of \cite{gkp} (PDF pages).

\begin{enumerate}[label=(I\arabic*),ref=(I\arabic*),leftmargin=3em]
\item\label{in:es} \emph{Edwards--Sokal coupling} \cite[Propositions~2.7, 2.11,
Corollary~2.13]{gkp}. \(\mu^0_\Lambda\) is the spin marginal and \(\varphi^0_\Lambda\)
the \((\psi,\omega)\) marginal of one coupling;
\(\mu^0_\Lambda(\sigma_x\sigma_y)=\varphi^0_\Lambda[x\leftrightarrow y]\); given
\((\psi,\omega)\) the clusters receive independent uniform signs; given \(\sigma\),
the edges with equal nonzero endpoint spins are open independently with
probability \(p\). Given \(\psi\), \(\omega\) is the random-cluster measure with
cluster weight \(2\) on \((V_\psi,E_\psi)\).
\item\label{in:fkg} \emph{Positive association.} \(\Psi^\xi_\Lambda\) is positively
associated \cite[Lemma~2.14]{gkp}, which GKP derive from Graham--Grimmett
\cite[Theorem~5.3]{gg}; \(\varphi^\xi_\Lambda\) is positively associated for the
joint order on \((\psi,\omega)\) \cite[Proposition~2.15]{gkp}. Both pass to
infinite-volume limits.
\item\label{in:mono} \emph{Monotonicity.} \(\varphi^\xi_{\Lambda,p,a}\) is
stochastically increasing in \(p\), \(a\) and \(\xi\) \cite[Proposition~2.16]{gkp}
(from \cite{gg}); free measures increase with the domain
\cite[Proposition~2.22]{gkp}. Domain Markov property: \cite[Proposition~2.9,
(2.5)]{gkp}; finite energy: \cite[Proposition~2.10]{gkp}. Both monotonicity
statements hold for all \(p,a\in[0,1]\).
\item\label{in:inf} \emph{Infinite volume} \cite[Proposition~3.1]{gkp}:
\(\varphi^0=\lim\varphi^0_\Lambda\) exists, is a Gibbs measure, is invariant under the
automorphisms of \(\Z^2\), and is mixing under translations.
\item\label{in:crit} \emph{Critical points} \cite[Propositions~6.13, 6.15, 6.16,
6.17]{gkp}. At \(p=\pc(a)\) exactly one of (ContCrit), (DiscontCrit) holds, and
\(m_+>0\) iff (DiscontCrit). Under (DiscontCrit) there is \(c>0\) with
\(\varphi^0[0\leftrightarrow\partial^\ext\Lambda_n]\le e^{-cn}\) for all \(n\ge1\); in
our notation \(\varphi^0[0\leftrightarrow\partial\Lambda_n]\le e^{-c(n-1)}\) and
\(\tau(0,x)\le e^ce^{-c\|x\|_\infty}\). Under (ContCrit),
\(\varphi^1[0\leftrightarrow\partial^\ext\Lambda_n]\ge c/n\) and \(\varphi^1=\varphi^0\).
The set of \(a\) where (DiscontCrit) holds is open \cite[Theorem~1.4 (TriCrit)]{gkp}.
At a continuous critical point the uniform crossing estimate
\cite[(6.1)]{gkp} holds: for every \(\varrho>0\) there is \(c_\varrho\in(0,\frac12)\)
such that, for every boundary condition \(\xi\),
\(\varphi^\xi_{[-n,(\varrho+1)n]\times[-n,2n]}[H_{[0,\varrho n]\times[0,n]}]\in(c_\varrho,1-c_\varrho)\),
\(H_R\) being a left--right open crossing of \(R\). (Indeed at \(p=\pc(a)\) neither
(SubCrit) nor (SupCrit) holds; case (ii) of the proof of
\cite[Proposition~6.1]{gkp} gives (DiscontCrit), so (ContCrit) forces case (i)
and hence (6.1).) Finally \(m_+=0\) for \(\Delta\ge-\log4\)
\cite[Theorem~1.2]{gkp}, and \(\mu^+_{\beta,\Delta}(\sigma_0)\) is nondecreasing in
\(\beta\) \cite[Definition~3.2 and the remark after it]{gkp}.
\item\label{in:mix} \emph{The free spin state.} \(\mu^0_{X(\Delta)}\) is mixing
\cite[Corollary~9.3]{gkp}, and \(\mu^0_{\beta,\Delta}\) is mixing whenever
\(\varphi^0[0\leftrightarrow\infty]=0\) \cite[Lemma~9.2]{gkp}. \(\mu^0\) satisfies the
FKG inequality for the spin order (the pair log-weight \(\beta st\) has
nonnegative mixed difference \(\beta(s'-s)(t'-t)\) and single-site terms cancel;
see \cite[\S9.2]{gkp}). It is Gibbs for the nearest-neighbour specification, so
\(\mu^0(\sigma_x=s\mid\sigma_y,y\neq x)=e^{\Delta s^2+\beta sS}/(1+2e^\Delta\cosh\beta S)\)
with \(S=\sum_{y\sim x}\sigma_y\), which is at least some \(c(\beta,\Delta)>0\) for
every \(s\).
\item\label{in:perc} \emph{(Perc)} \cite[Theorem~1.4]{gkp}: \(m_+=0\) at \(X(\Delta)\)
iff there is no infinite nn-cluster of \(\{0,-1\}\) spins under \(\mu^0_{X(\Delta)}\).
\item\label{in:ghm} \emph{Non-coexistence} \cite[Theorem~5.18]{ghm}. Let \(\mu\) be an
automorphism-invariant, ergodic probability measure on \(\{0,1\}^{\Z^2}\) with finite
energy and positive correlations. Then \(\mu\)-a.s.\ there are not both an infinite
open nn-cluster and an infinite closed \(*\)-cluster. Automorphism invariance means
translations, reflections and exchange of the axes; finite energy is in the sense
of \cite[Definition~5.16]{ghm}: \(\mu(X\equiv\eta\text{ on }\Lambda\mid X\text{ off }\Lambda)>0\)
for every finite \(\Lambda\). The original theorem, with separate ergodicity in
place of finite energy, is due to Gandolfi, Keane and Russo \cite{gkr}; we use
only the version of \cite{ghm}.
\item\label{in:kst} \emph{Crossings} \cite[Theorem~1]{kst}. For every \(\varrho\ge1\)
there is a homeomorphism \(\psi_\varrho:[0,1]\to[0,1]\) such that for every bond
percolation measure \(P\) on \(\Z^2\) that is invariant under translations, the
\(\pi/2\) rotation and the reflection in the \(y\)-axis and in which increasing
events are positively correlated, and for all \(n\ge1\),
\(P[C(\varrho n,n)]\ge\psi_\varrho(P[C(n,\varrho n)])\). Here
\(R(m,n)=[-m,m]\times[-n,n]\) and \(C(m,n)\) is a left--right open crossing inside
\(R(m,n)\). No ergodicity or finite energy is assumed, and \(\psi_\varrho\) depends
on \(\varrho\) only. It is increasing: the point mass on the all-closed
configuration is admissible and forces \(\psi_\varrho(0)=0\).
\item\label{in:biskup} \emph{Chessboard estimate} \cite{biskup}: Corollary~5.4
(a torus Hamiltonian of the form \(-H=A+\vartheta A+\sum_\alpha C_\alpha\vartheta C_\alpha\)
gives a reflection-positive torus Gibbs measure) and Theorem~5.8 in the event
form (5.35), with \(z_L\) as in (5.47). Blocks are \(\{0,\dots,B\}^d\), neighbouring
blocks share boundary sites, reflections are through planes of sites, and \(B=1\)
is allowed (as used in \cite[\S6.2]{biskup}).
\item\label{in:dual} \emph{Matching duality.} For the matching pair (\(\Z^2\) with
nn-adjacency, \(\Z^2\) with \(*\)-adjacency), in annuli: for \(R<R'\) and any
two-colouring of \(\Z^2\), either colour~1 has a \(*\)-circuit in
\(\Lambda_{R'}\setminus\Lambda_R\) surrounding \(\Lambda_R\) or colour~2 has an
nn-path in \(\Lambda_{R'}\setminus\Lambda_R\) from \(\partial\Lambda_{R+1}\) to
\(\partial\Lambda_{R'}\), and not both; the same with nn and \(*\) exchanged; and
the analogous statement for crossings of rectangles \cite[\S\S2.2--2.3]{kesten82}.
\item\label{in:curve} \emph{The critical curve.} \(\bc\) is continuous and
nonincreasing \cite[Theorem~1.1]{gkp} and strictly decreasing
\cite[Theorem~1]{pei-curve}. So \(\Delta\mapsto X(\Delta)\) and
\(\Delta\mapsto(\pc(a_\Delta),a_\Delta)\) are continuous.
\end{enumerate}

\subsection{The class \texorpdfstring{\(\Mc\)}{M} and the mass}

For a finite \(\Lambda'\subset\Z^2\) and fugacities \((\lambda_x)_{x\in\Lambda'}\) with
\(0<\lambda_x\le\lambda\), let \(\nu\) be the measure on compatible pairs
\((\psi,\omega)\) on \(\Lambda'\) (all sites outside \(\Lambda'\) vacant) with weight
\[
  \prod_{x\in\Lambda'}\lambda_x^{\psi_x}\prod_{e\in E_\psi}\Big(\frac{p}{1-p}\Big)^{\omega_e}
  r^{|E_\psi|}\,2^{k(\psi,\omega)}.
\]
Let \(\Mc\) be the class of all such measures. With \(\lambda_x\equiv\lambda\) this is
\(\varphi^0_{\Lambda'}\).

\begin{lemma}[Domination]\label{lem:dom}
For \(\nu\in\Mc\) on \(\Lambda'\) and \(f\) increasing and measurable in \(\Lambda'\),
\(\nu(f)\le\varphi^0_{\Lambda'}(f)\le\varphi^0(f)\).
\end{lemma}

\begin{proof}
\(\nu(f)=\varphi^0_{\Lambda'}(fg)/\varphi^0_{\Lambda'}(g)\) with
\(g=\prod_x(\lambda_x/\lambda)^{\psi_x}\), which is decreasing. By \ref{in:fkg},
\(\varphi^0_{\Lambda'}(fg)\le\varphi^0_{\Lambda'}(f)\varphi^0_{\Lambda'}(g)\). The second
inequality is domain monotonicity \ref{in:mono} and the limit \ref{in:inf}.
\end{proof}

This is equivalent to GKP's statement that closed boundary edges are dominated by
vacant boundary vertices \cite[Proposition~2.19]{gkp}.

\begin{lemma}[The mass]\label{lem:mass}
At every \((\beta,\Delta)\), \(m=\lim_n(-\frac1n\log\tau(0,ne_1))\) exists, and
\(\tau(0,x)\le e^{-m\|x\|_\infty}\) for all \(x\in\Z^2\).
\end{lemma}

\begin{proof}
By \ref{in:fkg} and translation invariance,
\(\tau(0,(n+k)e_1)\ge\tau(0,ne_1)\tau(0,ke_1)\), so the infimum defining \(m\) is a
limit and \(\tau(0,ne_1)\le e^{-mn}\) for all \(n\). For \(x\) with
\(\|x\|_\infty=|x_1|=n\), FKG and the reflection in the horizontal axis give
\(\tau(0,2ne_1)\ge\tau(0,x)\tau(x,2ne_1)=\tau(0,x)^2\). The other faces follow by the
reflection in the vertical axis and the \(\pi/2\) rotation \ref{in:inf}.
\end{proof}

\section{Continuous points and the one-scale test}\label{sec:cont}

\begin{proof}[Proof of Theorem~\ref{thm:cont}]
Under the free Edwards--Sokal coupling \ref{in:es}, \(\psi_x=\sigma_x^2\), and both
endpoints of an open FK edge are occupied. By \ref{in:crit}, \(m_+=0\) means
(ContCrit) and the crossing estimate (6.1) holds. For an integer \(s\ge1\) consider
the four strips \([-2s,2s]\times[s,2s]\), its reflection in the horizontal axis,
and their quarter turns. A long-direction open crossing of each produces an
occupied nn-circuit surrounding \(\Lambda_{s-1}\): adjacent crossings share a vertex
in the common corner square, because one traverses it horizontally and the other
vertically. Choosing one shared vertex in each corner and joining them along the
strips gives a closed walk that winds once around the origin (each strip is
convex and avoids the origin), so its edges contain a simple surrounding cycle.
All four crossing events are increasing in the joint FK variables.

For any admissible boundary condition on \(\Lambda_{4s}\), each strip has crossing
probability at least \(c_4>0\): its enlargement by \(s\) in every direction lies in
\(\Lambda_{3s}\), and conditioning outside that enlargement gives a boundary
condition covered by (6.1), by the domain Markov property \ref{in:mono}. By
positive association \ref{in:fkg} in the common box \(\Lambda_{4s}\), the circuit
event \(C_s\), which is measurable on the four strips, has probability at least
\(\delta=c_4^4\) for every boundary condition on \(\Lambda_{4s}\). (This conditional
statement concerns the joint FK variables; conditioning on an arbitrary exterior
\emph{spin} configuration would require a separate argument.)

A vacant \(*\)-path cannot cross this circuit: a unit axial or diagonal lattice
segment cannot cross the interior of a unit horizontal or vertical lattice edge
transversely, so a path from the inside to the outside must visit a circuit
vertex, and all of these are occupied.

Take \(s_j=2r\,8^j\) with \(2s_j<R\). For each \(j\), every event \(C_{s_i}\) with
\(i>j\) is measurable outside the FK coordinates resampled in \(\Lambda_{4s_j}\)
(including all edges incident to it). Apply the uniform bound successively,
starting with the conditional probability at the smallest scale given failures
at the larger scales. In a large finite free box,
\[
  \varphi^0\Big(\bigcap_{j=0}^{k-1}C_{s_j}^{\,c}\Big)\le(1-\delta)^k .
\]
The arm event, taken with its endpoint at first hit of \(\partial\Lambda_R\), and the
finitely many circuit events are local, so the bound passes to the
infinite-volume limit. An arm in the annulus requires all \(k\) failures. Counting
the scales gives the claim with \(\alpha=-\log(1-\delta)/\log8\) and a constant
\(C\) depending only on \(\delta\). Letting \(R\to\infty\) and taking a countable
union over base points, with translation invariance, excludes an infinite
cluster anywhere. The argument gives FK circuits at arbitrarily large scales
almost surely and does not assume independence across annuli
\cite[Propositions~2.9, 2.11 and 2.15]{gkp}.
\end{proof}

\begin{remark}\label{rem:plus}
At every first-order critical point the \emph{plus} state instead has an
exponential upper bound on vacancy arms from a fixed box: GKP's Lemma~6.14 gives an
enclosing wired FK circuit in \(\Lambda_{2s}\setminus\Lambda_s\) with probability at
least \(1-e^{-cs}\) \cite[\S6.3]{gkp}. In the free state the same lemma supplies a
\emph{dual} closed circuit instead, and even with every site occupied a dual
circuit of closed FK edges has positive probability in any fixed annulus at
finite \(\beta\). The two boundary conditions cannot be interchanged in this
argument.
\end{remark}

\subsection{The covariance bound and the one-scale test}

\begin{lemma}[Covariance bound]\label{lem:cov}
Let \(\mu\) be a translation-invariant probability measure on \(\{-1,0,1\}^{\Z^2}\)
that is FKG for the spin order and invariant under the global spin flip. For
indicator functions \(f,g\) of arbitrary events depending on the spins in disjoint
finite sets \(S,T\),
\(|\Cov(f,g)|\le\sum_{x\in S,y\in T}\mu(\sigma_x\sigma_y)\).
\end{lemma}

\begin{proof}
Let \(U=\sum_{x\in S}\sigma_x\) and \(V=\sum_{y\in T}\sigma_y\). Increasing one
coordinate by one step raises \(U\) by at least one and changes \(f\) by at most
one, so \(U\pm f\) and \(V\pm g\) are increasing. Adding the two FKG inequalities
with equal signs, \(\Cov(U+f,V+g)\ge0\) and \(\Cov(U-f,V-g)\ge0\), gives
\(\Cov(f,g)\ge-\Cov(U,V)\); adding the two with opposite signs gives
\(\Cov(f,g)\le\Cov(U,V)\). By flip symmetry \(\mu(\sigma_x)=0\), so
\(\Cov(U,V)=\sum_{S\times T}\mu(\sigma_x\sigma_y)\).
\end{proof}

This applies to occupation crossings even though occupation is not monotone in
the spin order.

\begin{proposition}[One-scale test]\label{prop:onescale}
Let \((\beta,\Delta)\) be a first-order critical point, and let \(C,m>0\) with
\(\tau(0,x)\le Ce^{-m\|x\|_\infty}\) (they exist by \ref{in:crit}). With
\(M=12\,800\) and \(K=625C\), for all \(s\ge1\)
\[
  a_{10s}\le M\big[a_s^2+Ks^4e^{-6ms}\big].
\]
Consequently there is \(s_0(\beta,\Delta)<\infty\) such that \(a_s\le1/(4M)\) for even
one \(s\ge s_0\) implies that the zeros \(*\)-percolate \(\mu^0\)-almost surely,
and \(\sum_ja_{10^js}<\infty\).
\end{proposition}

\begin{proof}
At a first-order point \(\varphi^0\) has no infinite cluster \ref{in:crit}, so
assigning independent signs to its finite clusters gives
\(\mu^0(\sigma_x\sigma_y)=\varphi^0[x\leftrightarrow y]=\tau(x,y)\) in infinite volume;
\(\mu^0\) is FKG and flip invariant \ref{in:mix}. So Lemma~\ref{lem:cov} applies with
the bound \(\tau(x,y)\le Ce^{-m\|x-y\|_\infty}\).

\emph{Recursion.} Take nets on \(\partial\Lambda_{10s}\) and \(\partial\Lambda_{20s}\)
of mesh \(s\), with centres on the respective boundaries: \(80\) and \(160\)
centres, so \(M=80\cdot160\) pairs. An occupied path from \(\Lambda_{10s}\) to
\(\partial\Lambda_{20s}\) contains a sub-path from some \(x\in\partial\Lambda_{10s}\) to
some \(y\in\partial\Lambda_{20s}\). For net centres \(c,c'\) within distance \(s\) of
\(x\), \(y\), stopping the forward or the reverse traversal on first reaching
distance \(2s\) from the centre shows that both events
\(\{c+\Lambda_s\conn{\occ}c+\partial\Lambda_{2s}\}\) and its analogue at \(c'\) occur.
Their supports are boxes of radius \(2s\) with at most \((4s+1)^2\le25s^2\) sites each,
at \(\ell^\infty\) distance at least \(10s-4s=6s\). By the union bound, translation
invariance and Lemma~\ref{lem:cov},
\(a_{10s}\le M[a_s^2+625Cs^4e^{-6ms}]\).

\emph{One small scale suffices.} Let \(s_j=10^js\), \(b_j=Ma_{s_j}\) and
\(e_j=M^2Ks_j^4e^{-6ms_j}\); the \(e_j\) are summable. Choose \(s_0\) so that
\(M^2Kt^4e^{-6mt}\le1/8\) for all \(t\ge s_0\). The recursion reads
\(b_{j+1}\le b_j^2+e_j\). From \(b_0\le1/4\) it keeps \(b_j\le1/2\), hence
\(b_{j+1}\le b_j/2+e_j\), and summation gives \(\sum_ja_{s_j}<\infty\).

\emph{Gluing.} Put \(L_j=8s_j\) and require long horizontal vacancy \(*\)-crossings of
\([L_j,20L_j]\times[-L_j,L_j]\) and vertical ones of
\([10L_j,20L_j]\times[-10L_j,10L_j]\). By matching duality \ref{in:dual}, each failure
implies an orthogonal occupied nn-crossing. It has displacement at least
\(2L_j=16s_j\), so it gives an occupied \(s_j\)-arm in one of a bounded number of
translates \(c+\Lambda_{s_j}\) centred on the starting side (at most \(153\), resp.\
\(161\)). The sum of the failure probabilities is finite, so by Borel--Cantelli
almost surely every required crossing occurs for all large \(j\). The vertical
crossing of index \(j\) and the horizontal crossing of index \(j\) cross
\([10L_j,20L_j]\times[-L_j,L_j]\) in orthogonal directions, and the vertical crossing
of index \(j\) and the initial segment of the horizontal crossing of index \(j+1\)
(which starts at \(L_{j+1}=10L_j\)) cross \([10L_j,20L_j]\times[-10L_j,10L_j]\) in
orthogonal directions. Two such \(*\)-paths share a site or cross inside a unit
face, and then their endpoints there are \(*\)-adjacent. So all these crossings
lie in one \(*\)-cluster of zeros, which is unbounded.
\end{proof}

\begin{remark}[Scope]\label{rem:scope}
The proof uses only exponential decay of \(\tau\), spin-flip symmetry, the spin FKG
property and invariance under translations and rotations. It therefore applies
verbatim at every \((\beta,\Delta)\) where these hold: at first-order critical points
\ref{in:crit} and for \(\beta<\bc(\Delta)\), where the Gibbs state is unique
(Lemma~\ref{lem:type0}) and its correlations decay exponentially
\cite[Theorem~1.5]{gkp}. The same proof with the colours exchanged gives the
recursion for \(b_s\) used in Section~\ref{sec:structure}. By Lemma~\ref{lem:mass} one
may take \(C=1\) and \(m\) the mass, in which case \(s_0=s_0(m)\) of
Section~\ref{sec:intro} works.
\end{remark}

\section{Structure at first-order points}\label{sec:structure}

\begin{theorem}\label{thm:dich}
Let \((\beta,\Delta)\) be a first-order critical point. Under \(\mu^0\):
\begin{enumerate}[label=(\alph*)]
\item Almost surely every \(*\)-cluster of \(+\) spins is finite and every
\(*\)-cluster of \(-\) spins is finite.
\item \(\mu^0(\exists\text{ infinite occupied nn-cluster and }\exists\text{ infinite
}*\text{-cluster of zeros})=0\). (This part holds at every \((\beta,\Delta)\) at which
\(\varphi^0\) has no infinite cluster.)
\item There is \(s_0=s_0(\beta,\Delta)\) such that exactly one of the following holds.
\begin{itemize}[leftmargin=3em]
\item[\textup{(P)}] \(a_s\to0\) as \(s\to\infty\), and almost surely the zeros have an
infinite \(*\)-cluster.
\item[\textup{(N)}] \(a_s\ge1/(4M)\) for every \(s\ge s_0\); for every even \(s\ge s_0\),
\[
  \mu^0(\exists\text{ occupied nn-circuit in }\Lambda_{2s}\setminus\Lambda_{s-1}\text{
  surrounding the origin})\ge\cs;
\]
almost surely infinitely many disjoint occupied
nn-circuits surround the origin, all but finitely many of them carry spins of both
signs, and every \(*\)-cluster of zeros is finite.
\end{itemize}
\item With \(c\) the constant of \ref{in:crit}, for all \(s\ge1\) and \(L\ge1\),
\begin{multline*}
  \mu^0\big(\exists\text{ occupied nn-circuit surrounding }\Lambda_{s-1},\text{ inside
  }\Lambda_{2s},\text{ with at most }L\text{ edges}\big)\\
  \le(s+1)e^{-c(s-1)}(\tanh\beta)^{-L}.
\end{multline*}
\end{enumerate}
\end{theorem}

So at a first-order point the answer to the Question is yes iff (N) fails, and
(N) is an all-scales statement with a universal lower bound. In case (N), for
every even \(s\ge s_0\), with probability at least \(\cs/2\) the annulus
\(\Lambda_{2s}\setminus\Lambda_{s-1}\) contains an occupied circuit and every such circuit
has more than \((c(s-1)-\log(2(s+1)/\cs))/|\log\tanh\beta|\) edges: set the bound in
(d) equal to \(\cs/2\).

\begin{proof}[Proof of (a) and (b)]
Let \(X_x=\psi_x\) and \(Y_x=\ind\{\sigma_x\in\{0,-1\}\}\). Both fields are
automorphism invariant (\ref{in:inf} for \(\varphi^0\); \(\mu^0\) is obtained from
\(\varphi^0\) by the coupling \ref{in:es}). Both are ergodic under translations:
\(X\) by \ref{in:inf}, \(Y\) by \ref{in:mix}. \(X\) is positively associated by
\ref{in:fkg}. \(Y\) is a decreasing function of \(\sigma\), and two decreasing
functions are positively correlated under an FKG measure, so \(Y\) is positively
associated by \ref{in:mix}. Finite energy: by \ref{in:mix},
\(\mu^0(\sigma_x=s\mid\sigma_y,y\neq x)\in[c,1-c]\) for each \(s\); conditioning on
the coarser \(\sigma\)-fields generated by \((X_y)_{y\neq x}\) or \((Y_y)_{y\neq x}\) keeps
the conditional probabilities of \(X_x=1\) and of \(Y_x=1\) in \([c,1-c]\). By the
chain rule (or the DLR equations on \(\Lambda\)) this single-site bound gives
\(\mu(X\equiv\eta\text{ on }\Lambda\mid X\text{ off }\Lambda)\ge c^{|\Lambda|}\) for every
finite \(\Lambda\) and every \(\eta\), which is finite energy in the sense of
\cite[Definition~5.16]{ghm}; likewise for \(Y\).

Applying \ref{in:ghm} to \(X\) (open = occupied, closed = zero) gives (b). At a
first-order point \ref{in:perc} gives an infinite nn-cluster of \(\{0,-1\}\) spins with
positive probability, hence almost surely by ergodicity. Applying \ref{in:ghm} to
\(Y\) then shows that its complement, the \(+\) spins, has no infinite
\(*\)-cluster. The spin flip preserves \(\mu^0\), which gives the statement for
\(-\).
\end{proof}

\begin{proof}[Proof of (c)]
\emph{The recursion applies.} By \ref{in:es} and \ref{in:crit},
\(\tau(0,x)\le e^ce^{-c\|x\|_\infty}\), so Proposition~\ref{prop:onescale} holds with
some \(s_0\).

\emph{Case split.} If \(a_s<1/(4M)\) for some \(s\ge s_0\),
Proposition~\ref{prop:onescale} gives \(\sum_ja_{10^js}<\infty\) and \(*\)-percolation
of zeros. To see \(a_t\to0\) along all \(t\), let \(s_j=10^js\) and
\(4s_j\le t\le40s_j\). An occupied path from \(\Lambda_t\) to \(\partial\Lambda_{2t}\)
contains a sub-path that starts at some \(x\in\partial\Lambda_t\) and has
\(\ell^\infty\)-diameter at least \(t\ge4s_j\). Cover \(\partial\Lambda_t\) by at most
\(8t/s_j+8\le328\) boxes \(c+\Lambda_{s_j}\); the sub-path leaves \(c+\Lambda_{2s_j}\)
for the centre \(c\) with \(x\in c+\Lambda_{s_j}\). By translation invariance
\(a_t\le328\,a_{s_j}\to0\). This is (P).

Otherwise \(a_s\ge1/(4M)\) for all \(s\ge s_0\), and we derive the rest of (N).

\emph{From arms to circuits.} Let \(\eta_{xy}=\psi_x\psi_y\) for nearest neighbours
\(x,y\). This is a bond percolation process on \(\Z^2\); its law under \(\mu^0\) is
invariant under the symmetry group of \ref{in:kst} by \ref{in:inf}, and it is
positively associated, because an event increasing in \(\eta\) is increasing in
\(\psi\) \ref{in:fkg}. An \(\eta\)-open path is exactly an occupied nn-path with at
least one edge. So \ref{in:kst} applies to \(\eta\) verbatim.

Let \(s\ge s_0\) be even. Take an occupied nn-path from \(\Lambda_s\) to
\(\partial\Lambda_{2s}\), stopped when it first hits \(\partial\Lambda_{2s}\), and suppose
that it ends on the side \(\{x_1=2s\}\). After its last visit to the line
\(\{x_1=s\}\) it stays in \([s,2s]\times[-2s,2s]\) and joins the left side of that
rectangle to its right side. This rectangle is the translate by \((3s/2,0)\) of
\(R(s/2,2s)\) (here \(s\) even is used). Using the \(\pi/2\) rotation for the other
three sides,
\[
  a_s\le4\mu^0[C(s/2,2s)],\qquad\text{hence}\qquad
  \mu^0[C(2s,s/2)]\ge\psi_4(a_s/4)\ge\psi_4(1/(16M)).
\]
The rectangle \([-2s,2s]\times[s,2s]\) is a translate of \(R(2s,s/2)\). If it and its
three rotations are crossed in the long direction by occupied nn-paths, the four
crossings intersect pairwise in the corner squares and contain an occupied
nn-circuit in \(\Lambda_{2s}\setminus\Lambda_{s-1}\) around the origin. The four events
are increasing in \(\psi\), so \ref{in:fkg} gives probability at least
\(\psi_4(1/(16M))^4=\cs\).

\emph{Almost-sure consequences.} The event that infinitely many disjoint occupied
nn-circuits surround the origin has probability at least \(\cs\): it contains the
\(\limsup\) over \(s=4^j\ge s_0\) of the circuit events, whose annuli
\(\Lambda_{2\cdot4^j}\setminus\Lambda_{4^j-1}\) are pairwise disjoint. It is translation
invariant, because among disjoint circuits around the origin only finitely many
can fail to surround a given point \(x\) (each of those meets a fixed path from
\(0\) to \(x\)). So it has probability one by ergodicity. An occupied circuit around
\(\Lambda_k\) blocks every \(*\)-path of zeros from \(\Lambda_k\) to infinity, so almost
surely all \(*\)-clusters of zeros are finite. By \ref{in:perc} and flip symmetry
there is almost surely an infinite nn-cluster of \(\{0,-1\}\) spins and one of
\(\{0,+1\}\) spins; both meet \(\Lambda_{n_0}\) for some \(n_0=n_0(\sigma)\). A circuit
around \(\Lambda_{n_0}\) made only of \(+\) spins would cut the first from infinity,
one made only of \(-\) spins the second. So every occupied circuit around
\(\Lambda_{n_0}\) carries both signs. This is (N). The alternatives (P) and (N)
exclude each other because of the statements about zeros.
\end{proof}

\begin{proof}[Proof of (d)]
Fix a finite box \(\Lambda\supset\Lambda_{2s}\). Given \(\psi\), \(\omega\) is the FK measure
with cluster weight \(2\) on the finite graph \((V_\psi,E_\psi)\) \ref{in:es}. For every
edge \(e\in E_\psi\), the conditional probability that \(e\) is open given the other
edges is \(p\) or \(p/(2-p)\), so it is at least \(p/(2-p)=\tanh\beta\). FK measures
are positively associated, so every fixed set \(\Gamma\) of \(L\) edges of \(E_\psi\)
is entirely open with conditional probability at least \((\tanh\beta)^L\). Choose,
for every \(\psi\) in the event
\(E_L=\{\exists\text{ occupied nn-circuit around }\Lambda_{s-1}\text{ inside }\Lambda_{2s}\text{
with at most }L\text{ edges}\}\), one such circuit \(\Gamma(\psi)\). Then
\[
  \varphi^0_\Lambda\big[\exists\text{ open circuit around }\Lambda_{s-1}\text{ inside
  }\Lambda_{2s}\big]\ge(\tanh\beta)^L\,\Psi^0_\Lambda[E_L].
\]
Both events are measurable in \(\Lambda_{2s}\); let \(\Lambda\uparrow\Z^2\). An open
circuit around \(\Lambda_{s-1}\) contains a vertex \((j,0)\) with \(s\le j\le2s\) and a
vertex with first coordinate at most \(-s\), so \((j,0)\) is connected to
\((j,0)+\partial\Lambda_s\). By \ref{in:crit}, translation invariance and a union bound
over \(j\), the left side is at most \((s+1)e^{-c(s-1)}\).
\end{proof}

\begin{remark}\label{rem:dich}
(1) Part (c) holds verbatim at any \((\beta,\Delta)\) at which \(\tau\) decays
exponentially and \(\varphi^0\) has no infinite cluster, in particular for
\(\beta<\bc(\Delta)\) \cite[Theorem~1.5]{gkp}, except for the sentence about signs.
(2) In case (N), each of the infinitely many sign-changing circuits contains at
least two nn-edges with opposite spins. Such an edge is closed in \(\omega\) and joins
two different FK clusters: these are the bridges of Section~\ref{sec:bridge}.
(3) By (b), case (N) splits into (N1), where the occupied sites percolate, and (N2),
where neither occupied sites nor zeros percolate. Theorem~\ref{thm:tri} separates the
two by one-scale criteria.
\end{remark}

\subsection{Proof of the trichotomy}

Let \(\psi_4\) be as in \ref{in:kst}, \(\gamma_*:=1-\psi_4^{-1}(1-1/(16M))\), so that
\(\css=\gamma_*^4\). Since \(\psi_4\) is an increasing homeomorphism of \([0,1]\),
\(\psi_4^{-1}(t)<1\) for \(t<1\), and \(\gamma_*>0\).

\begin{proof}[Proof of Theorem~\ref{thm:tri}]
\emph{Step 1 (the recursion for zeros).} Lemma~\ref{lem:cov} bounds covariances of
arbitrary local events. Take the nets of the proof of
Proposition~\ref{prop:onescale} on \(\partial\Lambda_{10s}\) and \(\partial\Lambda_{20s}\).
A \(*\)-path of zeros from \(\Lambda_{10s}\) to \(\partial\Lambda_{20s}\) contains a sub-path
from some \(x\in\partial\Lambda_{10s}\) to some \(y\in\partial\Lambda_{20s}\); a \(*\)-path changes
each coordinate by at most one per step, so it visits every sphere
\(c+\partial\Lambda_k\) between its endpoints' distances from \(c\). With \(c,c'\) the
net points within distance \(s\) of \(x,y\), the events
\(\{c+\Lambda_s\conn{0,*}c+\partial\Lambda_{2s}\}\) and its analogue at \(c'\) both occur,
and their supports are boxes of radius \(2s\) at distance at least \(6s\). The union
bound and Lemma~\ref{lem:cov} with Lemma~\ref{lem:mass} give
\begin{equation}\label{eq:brec}
  b_{10s}\le M\big[b_s^2+625\,s^4e^{-6m's}\big],
\end{equation}
and the same for \(a\) (Proposition~\ref{prop:onescale}).

\emph{Step 2 (one small scale suffices).} Let \(s\ge s_0\) and \(b_s<1/(4M)\). With
\(s_j=10^js\), \(B_j=Mb_{s_j}\) and \(e_j=M^2\cdot625\cdot s_j^4e^{-6m's_j}\le1/8\),
\eqref{eq:brec} reads \(B_{j+1}\le B_j^2+e_j\); \(B_0\le1/4\) gives \(B_j\le1/2\) for all
\(j\), then \(B_{j+1}\le B_j/2+e_j\) and \(\sum_jb_{s_j}<\infty\). The covering argument of
Theorem~\ref{thm:dich}(c) gives \(b_t\le328\,b_{s_j}\) for \(4s_j\le t\le40s_j\), so
\(b_t\to0\). Gluing, with the colours exchanged: put \(L_j=8s_j\) and ask for an
occupied nn-crossing of \([L_j,20L_j]\times[-L_j,L_j]\) in the long direction and of
\([10L_j,20L_j]\times[-10L_j,10L_j]\) in the vertical direction. By matching duality
\ref{in:dual}, failure of the first gives a vertical \(*\)-crossing of zeros with
displacement \(2L_j=16s_j\) that starts in one of at most \(153\) boxes
\(c+\Lambda_{s_j}\) centred on the bottom side and leaves \(c+\Lambda_{2s_j}\); failure of
the second gives a horizontal one starting in one of at most \(161\) boxes. So the
failure probabilities are at most \(153\,b_{s_j}\) and \(161\,b_{s_j}\), which are summable.
By Borel--Cantelli all crossings occur for large \(j\). Two nn-paths that cross the
same rectangle in orthogonal directions share a site; consecutive crossings cross
\([10L_j,20L_j]\times[-L_j,L_j]\), respectively \([10L_j,20L_j]\times[-10L_j,10L_j]\), in
orthogonal directions. Their union is an infinite occupied nn-cluster.

\emph{Step 3 (crossings for zeros).} Let \(s\ge s_0\) be even and \(b_s\ge1/(4M)\).
For a rectangle \(R\) write \(Z_v(R)\), \(Z_h(R)\) for a top--bottom, resp.\ left--right,
\(*\)-crossing of \(R\) by zeros. A \(*\)-path of zeros from \(\Lambda_s\) to
\(\partial\Lambda_{2s}\), stopped on \(\partial\Lambda_{2s}\), ends on one of four sides; if
on \(\{x_1=2s\}\), its part after the last visit to \(\{x_1=s\}\) crosses
\([s,2s]\times[-2s,2s]\) from left to right. By the \(\pi/2\) rotation,
\(b_s\le4\mu^0[Z_v(R(2s,s/2))]\). By duality \ref{in:dual}, \(Z_v(R)^c\) is the
occupied left--right crossing \(C(\cdot,\cdot)\) of \(R\). Theorem~1 of \cite{kst}
for the bond process \(\eta\), with \(\varrho=4\) and \(n=s/2\), exactly as in
Theorem~\ref{thm:dich}(c), reads \(\mu^0[C(2s,s/2)]\ge\psi_4(\mu^0[C(s/2,2s)])\), that is,
\[
  1-\mu^0[Z_v(R(2s,s/2))]\ge\psi_4\big(1-\mu^0[Z_v(R(s/2,2s))]\big),
\]
that is, \(\mu^0[Z_v(R(s/2,2s))]\ge1-\psi_4^{-1}(1-b_s/4)\ge\gamma_*\).
So each of the four rectangles \([-2s,2s]\times[s,2s]\) and its rotations is crossed in
the long direction by a \(*\)-path of zeros with probability at least \(\gamma_*\).
These events are decreasing in \(\psi\), hence positively correlated
\ref{in:fkg}. Two \(*\)-paths that cross a corner square in orthogonal directions
share a site or cross inside a unit face, and then their four sites are mutually
\(*\)-adjacent. So with probability at least \(\gamma_*^4=\css\) the annulus contains
a \(*\)-circuit of zeros around the origin. As in Theorem~\ref{thm:dich}(c),
ergodicity \ref{in:mix} upgrades ``for all even \(s\ge s_0\)'' to: almost surely
infinitely many disjoint \(*\)-circuits of zeros surround the origin; then every
occupied nn-cluster is finite.

\emph{Step 4 (assembling).} If \(a_s<1/(4M)\) for some \(s\ge s_0\),
Theorem~\ref{thm:dich}(c) gives \(a_t\to0\) and \(*\)-percolation of zeros (its proof
works with the recursion \eqref{eq:brec} for \(a\) and \(s_0=s_0(m')\)). If
\(b_s<1/(4M)\) for some \(s\ge s_0\), Step~2 gives \(b_t\to0\) and nn-percolation of
occupied sites. Both cannot happen, by Theorem~\ref{thm:dich}(b). If neither
happens, Theorem~\ref{thm:dich}(c) and Step~3 give the circuits and exclude both
infinite clusters. The three conclusions exclude each other, so each is
equivalent to its hypothesis, and the ``\(\to0\)'' forms follow.
\end{proof}

\begin{remark}\label{rem:tri}
The theorem holds at any \((\beta,\Delta)\) with \(m>0\) at which \(\varphi^0\) has no
infinite cluster (same proof; compare Remark~\ref{rem:dich}(1)). In case (N2) the
covariance bound across the annuli \(\Lambda_{2\cdot8^js_0}\setminus\Lambda_{8^js_0-1}\)
should give polynomial upper bounds for both one-arm events, peeling annuli from
the outside; we do not claim this.
\end{remark}

\subsection{Alternative (N1) seen from the disordered phase}

For \(\beta<\bc(\Delta)\) the Gibbs state is unique (Lemma~\ref{lem:type0}) and equals
\(\mu^0_{\beta,\Delta}\).

\begin{proposition}\label{prop:N1}
Let \(X(\Delta_0)=(\beta_0,\Delta_0)\) be a first-order critical point.
\begin{enumerate}[label=(\alph*)]
\item \(X(\Delta_0)\) is of type \textup{(N1)} iff the occupied sites nn-percolate in the
unique Gibbs state at \((\beta_0,\Delta')\) for some \(\Delta'<\Delta_0\), iff they do so
at \((\beta',\Delta_0)\) for some \(\beta'<\beta_0\).
\item If \(X(\Delta_0)\) is of type \textup{(P)}, the zeros \(*\)-percolate in the free
state at every \((\beta,\Delta)\le(\beta_0,\Delta_0)\) coordinatewise.
\item \(X(\Delta_0)\) is of type \textup{(N2)} iff the zeros do not \(*\)-percolate at
\(X(\Delta_0)\) and the occupied sites do not nn-percolate at any
\((\beta,\Delta)\le(\beta_0,\Delta_0)\), \((\beta,\Delta)\neq(\beta_0,\Delta_0)\).
\end{enumerate}
\end{proposition}

\begin{proof}
(b) and the ``if'' parts of (a): \(\Psi^0_{\beta,\Delta}\ord\Psi^0_{\beta_0,\Delta_0}\) for
\((\beta,\Delta)\le(\beta_0,\Delta_0)\) (\ref{in:mono}, in infinite volume), and
percolation of occupied sites is increasing, of zeros decreasing. ``Only if'' in
(a): let \(m_0=m(\Delta_0)\) and \(s_0=s_0(m_0)\). By Theorem~\ref{thm:tri} there is
\(s\ge s_0\) with \(b_s(\beta_0,\Delta_0)<1/(4M)\). The complement of the zero-arm event
is increasing and local, so
\[
  1-b_s(\beta_0,\Delta')=\sup_\Lambda\Psi^0_{\Lambda,\beta_0,\Delta'}(\cdot)\ \uparrow\
  \sup_\Lambda\Psi^0_{\Lambda,\beta_0,\Delta_0}(\cdot)=1-b_s(\beta_0,\Delta_0)\quad\text{as
  }\Delta'\uparrow\Delta_0
\]
(two monotone suprema commute; finite-volume probabilities are continuous). So
\(b_s(\beta_0,\Delta')<1/(4M)\) for \(\Delta'<\Delta_0\) close to \(\Delta_0\). At
\((\beta_0,\Delta')\), \(\tau\le\tau_{\beta_0,\Delta_0}\le e^{-m_0\|x\|_\infty}\)
(\ref{in:mono}, Lemma~\ref{lem:mass}), and Lemma~\ref{lem:cov} applies there
(translation invariance, spin-flip symmetry and FKG of the unique state). Steps~1--2
of the proof of Theorem~\ref{thm:tri} use only these inputs and give nn-percolation
of the occupied sites at \((\beta_0,\Delta')\). The same works in the variable \(\beta\).
(c) is the complement of (P) and (a), by Theorem~\ref{thm:tri}.
\end{proof}

So (N1) on the first-order line means that the occupied-percolation region of the
disordered phase reaches the first-order line from below, and the target is that it
does not, with nothing critical at the endpoint. Strict decrease of \(\bc\)
\ref{in:curve} is what makes \((\beta_0,\Delta')\), \(\Delta'<\Delta_0\), strictly
subcritical; it is not otherwise used.

\section{The free state along the first-order line}\label{sec:line}

\subsection{A two-sided finite-volume approximation}

\begin{lemma}\label{lem:fv}
Let \((\beta,\Delta)\) be arbitrary, \(N\ge1\), and \(A\) an increasing event depending only
on \(\psi\) on \(\Lambda_N\) and on \(\omega\) on edges inside \(\Lambda_N\). Then
\[
  \varphi^0_{\Lambda_{2N}}[A]\le\varphi^0[A]\le\varphi^0_{\Lambda_{2N}}[A]+\varphi^0[\Lambda_N\leftrightarrow\partial\Lambda_{2N}],
\]
where the last event is an \(\omega\)-open path inside \(\Lambda_{2N}\). If
\(\tau(0,x)\le e^{-m\|x\|_\infty}\), then
\(\varphi^0[\Lambda_N\leftrightarrow\partial\Lambda_{2N}]\le64N^2e^{-mN}\).
\end{lemma}

\begin{proof}
The lower bound is \ref{in:mono}. Fix \(N'>2N\) and work under
\(\varphi^0_{\Lambda_{N'}}\). Let \(\mathcal S\) be the union of \(\partial\Lambda_{2N}\) with
the set of sites of \(\Lambda_{2N}\) joined to \(\partial\Lambda_{2N}\) by an open path inside
\(\Lambda_{2N}\), and \(G:=\Lambda_{2N}\setminus\mathcal S\subset\Lambda_{2N-1}\). For
\(S\supset\partial\Lambda_{2N}\), \(\{\mathcal S=S\}\) holds iff every site of
\(S\setminus\partial\Lambda_{2N}\) is joined to \(\partial\Lambda_{2N}\) by open edges with both
ends in \(S\), and every edge between \(S\) and \(\Lambda_{2N}\setminus S\) is closed. This is
a condition on \(\omega\) on those edges only; it does not involve \(\psi\) on
\(\Lambda_{2N}\setminus S\) (closing an edge does not reveal the occupation on its far
side). Every neighbour of a site of \(G\) lies in \(G\cup S\). Condition on
\(\{\mathcal S=S\}\) and on the whole configuration off \(G\) (\(\psi\) off \(G\), \(\omega\) on
all edges not inside \(G\)). No open edge leaves \(G\), so the number of clusters splits
as \(k(\theta|_G)+k(\text{rest})\), and by \eqref{eq:weight} the conditional weight of
\(\theta|_G\) is
\[
  \prod_{y\in G}(\lambda r^{n_y})^{\psi_y}\prod_{e\in E_\psi,\,e\subset G}\Big(\frac{p}{1-p}\Big)^{\omega_e}
  r^{|E_\psi\cap E(G)|}\,2^{k(\theta|_G)},
\]
\(n_y\) being the number of occupied neighbours of \(y\) in \(S\). This measure is in
\(\Mc\), so it is dominated by \(\varphi^0_G\) (Lemma~\ref{lem:dom}), and
\(\varphi^0_G\ord\varphi^0_{\Lambda_{2N}}\) \ref{in:mono}. On
\(\{\mathcal S\cap\Lambda_N=\emptyset\}\) we have \(\Lambda_N\subset G\) and \(A\) is
\(G\)-measurable. Summing over \(S\) and integrating,
\[
  \varphi^0_{\Lambda_{N'}}[A\cap\{\mathcal S\cap\Lambda_N=\emptyset\}]\le
  \varphi^0_{\Lambda_{2N}}[A]\cdot\varphi^0_{\Lambda_{N'}}[\mathcal S\cap\Lambda_N=\emptyset].
\]
\(\{\mathcal S\cap\Lambda_N\neq\emptyset\}=\{\Lambda_N\leftrightarrow\partial\Lambda_{2N}\text{
inside }\Lambda_{2N}\}\) is local and increasing. Let \(N'\to\infty\) \ref{in:inf}. For the
last claim, an open path from \(\Lambda_N\) to \(\partial\Lambda_{2N}\) joins some
\(x\in\partial\Lambda_N\) to some \(y\) with \(\|y-x\|_\infty=N\); there are \(8N\) choices of
\(x\) and \(8N\) of \(y\). Only positive association of \(\varphi^0_G\) and domain
monotonicity are used, both valid for all \(p,a\in[0,1]\); neither monotonicity in
Holley's sense (false for this model \cite[\S8.1]{gkp}) nor weak monotonicity
\cite[Proposition~8.3]{gkp} is needed, so the lemma holds at every \((\beta,\Delta)\).
\end{proof}

The lemma is analogous to the infinite-volume step in the proof of
\cite[Lemma~6.14]{gkp}, stated here for general increasing events.

\subsection{Continuity}

\begin{theorem}\label{thm:cont-free}
Let \(J\subset D\) be an open interval with \(m(\Delta)\ge m_0>0\) on \(J\). For every
event \(A\) depending on \(\psi\) on \(\Lambda_n\) and on \(\omega\) inside \(\Lambda_n\) (not
necessarily monotone) and every \(N\ge n\),
\[
  \sup_{\Delta\in J}\big|\varphi^0_\Delta[A]-\varphi^0_{\Lambda_{2N},X(\Delta)}[A]\big|\le
  3(2n+1)^2\cdot64N^2e^{-m_0N}.
\]
Consequently \(\Delta\mapsto\varphi^0_\Delta[A]\) is continuous on \(\Du\). In particular
\(a_s\), \(b_s\), \(\rho(\Delta)=\mu^0_\Delta(\sigma_0^2)\) and \(\tau_\Delta(0,x)\) (each \(x\))
are continuous on \(\Du\), and so is the free susceptibility
\(\chi(\Delta)=\sum_x\tau_\Delta(0,x)\).
\end{theorem}

\begin{proof}
For increasing \(A\) this is Lemma~\ref{lem:fv} with Lemma~\ref{lem:mass}, without the
factor \(3(2n+1)^2\). In general, \(\varphi^0_{\Lambda_{2N}}\ord\varphi^0\) on
\(\Lambda_{2N}\) \ref{in:mono}, so there is a coupling \((\theta,\theta')\) of the two laws
with \(\theta\le\theta'\) coordinatewise (Strassen). Then
\[
  P(\theta\neq\theta'\text{ on }\Lambda_n)\le\sum_{x\in\Lambda_n}\big(\varphi^0[\psi_x=1]-\varphi^0_{\Lambda_{2N}}[\psi_x=1]\big)
  +\sum_{e\subset\Lambda_n}\big(\varphi^0[\omega_e=1]-\varphi^0_{\Lambda_{2N}}[\omega_e=1]\big).
\]
There are \(|\Lambda_n|+|E(\Lambda_n)|\le3(2n+1)^2\) terms, each at most \(64N^2e^{-m_0N}\)
by Lemma~\ref{lem:fv}. The finite-volume probability is a ratio of finite sums of
monomials in \(\lambda\), \(r\), \(p/(1-p)\), hence continuous in \((\beta,\Delta)\), and
\(\Delta\mapsto X(\Delta)\) is continuous \ref{in:curve}. A locally uniform limit of
continuous functions is continuous. The occupied-arm and zero-arm events are local
events of \(\psi\). \(\tau_\Delta(0,x)\) is the uniform limit of
\(\varphi^0_\Delta[0\leftrightarrow x\text{ inside }\Lambda_K]\), with error at most
\(\varphi^0_\Delta[0\leftrightarrow\partial\Lambda_K]\le8Ke^{-m_0K}\), and \(\chi\) is a
uniformly convergent sum by Lemma~\ref{lem:mass}.
\end{proof}

\begin{remark}
Lower semicontinuity of \(\Delta\mapsto\varphi^0_\Delta[A]\) for increasing \(A\) holds on
all of \(\R\) (a supremum of continuous functions). What Theorem~\ref{thm:cont-free}
adds is the upper bound: the free state cannot jump \emph{up} along the first-order
line. Off the critical curve this fails: the free states for \(\beta>\bc(\Delta)\)
converge to the wired state as \(\beta\downarrow\bc(\Delta)\) at a first-order point
(this uses \(\varphi^0=\varphi^1\) for \(\beta>\bc\), i.e.\ (SupCrit) for \(p>\pc(a)\)
\cite[Proposition~6.11, the remark before Proposition~6.16, Theorem~1.5]{gkp}, and
right-continuity of \(\varphi^1\)).
\end{remark}

\subsection{The uniformly first-order set}

\begin{proof}[Proof of Proposition~\ref{prop:Du}(a)]
\(\tau_\Delta(0,ne_1)=\sup_K\varphi^0_{\Lambda_K,X(\Delta)}[0\leftrightarrow ne_1\text{ inside
}\Lambda_K]\) is a supremum of continuous functions of \(\Delta\) (\ref{in:mono},
\ref{in:curve}), hence lower semicontinuous and positive. So
\(-\frac1n\log\tau_\Delta(0,ne_1)\) is upper semicontinuous, and so is the infimum
over \(n\). If \(\Delta\in D\) then (DiscontCrit) holds and
\(\tau_\Delta(0,ne_1)\le\varphi^0[0\leftrightarrow\partial^\ext\Lambda_{n-1}]\le e^{-c(n-1)}\),
so \(m(\Delta)\ge c>0\). If \(\Delta\notin D\) then (ContCrit) holds, \(\varphi^0=\varphi^1\)
and \(\varphi^0[0\leftrightarrow\partial^\ext\Lambda_n]\ge c/n\) \ref{in:crit}, while
Lemma~\ref{lem:mass} gives
\(\varphi^0[0\leftrightarrow\partial^\ext\Lambda_n]\le8(n+1)e^{-m(n+1)}\); so \(m(\Delta)=0\).
Superlevel sets of an upper semicontinuous function are closed.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:Du}(b)]
A point is in \(\Du\) iff it is interior to some \(K_\varepsilon\). Let \(U\subset D\) be a
nonempty open interval. Then \(U=\bigcup_{j\ge1}(K_{1/j}\cap U)\) is a countable union of
relatively closed sets, and \(U\) is a Baire space, so some \(K_{1/j}\cap U\) has
nonempty interior, which lies in \(\Du\).
\end{proof}

\begin{remark}\label{rem:tricrit}
That \(D\) is open is GKP's stated Theorem~1.4 (TriCrit). Its proof
\cite[proof of Proposition~6.16, last paragraph]{gkp} rests on a threshold
\(\delta'>0\) such that \(p_n<\delta'\) for one \(n\) forces exponential decay of \(p_n\);
openness needs \(\delta'\) locally bounded below, the same kind of uniformity as
\Hyp, together with upper semicontinuity of \(p_n\), which Step~1 of
Appendix~\ref{app:U} supplies. Proposition~\ref{prop:Du}(a)--(c) and everything
else in this paper except Proposition~\ref{prop:Du}(d) are unconditional relative to
GKP's stated results.
\end{remark}

\begin{proof}[Proof of Proposition~\ref{prop:Du}(c)]
\(\theta\) is strictly decreasing with \(\theta(\beta)<1\) iff \(\beta>\beta_\theta=5.7828\ldots\),
and \(\bc\) is continuous and decreasing from \(+\infty\) to \(\bc(\text{Ising})<\beta_\theta\)
\ref{in:curve}. So \(\cT=\{\bc>\beta_\theta\}\) is a half-line \((-\infty,\Delta_\cT)\), and
\(\Delta_\cT\ge-14.3526\) by Theorem~\ref{thm:explicit}(c). \(\cT\subset D\) and the zeros
nn-percolate there (Theorem~\ref{thm:explicit}(a),(b)), which is alternative (P) by
Theorem~\ref{thm:tri}.

For the mass, let \(\Delta\in\cT\), \(R\ge1\), and
\(O_R:=\{\exists\text{ occupied nn-path from }\Lambda_{R-1}\text{ to }\partial\Lambda_{2R+2}\}\),
an increasing local event of \(\psi\). Let \(\beta<\bc(\Delta)\) be close enough to
\(\bc(\Delta)\) that \(\beta\ge1\) and \(\theta(\beta)<1\), and \(\mu=\mu^0_{\beta,\Delta}\). By
Lemmas~\ref{lem:geom} and~\ref{lem:type0}, with probability at least \(1-\delta_R(\beta)\)
there is a \(*\)-circuit \(\Gamma\) of all-zero plaquettes in the plaquette annulus
\(\Lambda_{2R}\setminus\Lambda_R\) around \(\Lambda_R\). On this event \(O_R\) fails. Indeed,
given an occupied nn-path \(x_0,\dots,x_k\) from \(\Lambda_{R-1}\) to \(\partial\Lambda_{2R+2}\),
choose for each edge \(\{x_{i-1},x_i\}\) a plaquette \(\pi_i\) containing it. Consecutive
\(\pi_i\) share the site \(x_i\), so they are equal or \(*\)-adjacent; \(\pi_1\) has its
index in \(\Lambda_R\) and \(\pi_k\) has its index outside \(\Lambda_{2R}\); each \(\pi_i\) has at
least two occupied sites. A \(*\)-path of plaquettes from inside \(\Gamma\) to outside
\(\Gamma\) either shares a plaquette with it, impossible since \(\Gamma\) is all-zero, or
crosses it inside a \(2\times2\) block of plaquettes; in the second case the two
plaquettes of \(\Gamma\) in the block cover three of the four sites of each path
plaquette in the block, leaving at most one occupied site. So
\(\mu(O_R)\le\delta_R(\beta)\). Since \(O_R\) is increasing and local,
\[
  \Psi^0_{\bc,\Delta}(O_R)=\sup_\Lambda\Psi^0_{\Lambda,\bc,\Delta}(O_R)
  =\sup_\Lambda\lim_{\beta\uparrow\bc}\Psi^0_{\Lambda,\beta,\Delta}(O_R)
  \le\lim_{\beta\uparrow\bc}\delta_R(\beta)=\delta_R(\bc)
\]
(\ref{in:mono} for \(\Psi^0_\Lambda\ord\Psi^0\), continuity in \(\beta\) in finite volume,
continuity of \(\delta_R\) on \(\{\theta<1\}\)). For \(\|x\|_\infty\ge2R+2\) this gives
\(\tau_\Delta(0,x)\le\Psi^0_\Delta(O_R)\le\delta_R(\bc(\Delta))\), and
\(\delta_R(\beta)\le c(\beta)R\,\theta(\beta)^{R-1}\) with \(c\) continuous. Hence
\(m(\Delta)\ge\frac12|\log\theta(\bc(\Delta))|\), which is continuous and positive on
\(\cT\).
\end{proof}

Part (d) is proved in Appendix~\ref{app:U}, under Hypothesis \Hyp.

\subsection{Openness and the continuation alternative}

\begin{proof}[Proof of Theorem~\ref{thm:open}]
Let \(\Delta_0\in\cP\cap\Du\), and \(J\ni\Delta_0\) an open interval in \(D\) with
\(m\ge m_0>0\) on \(J\). Put \(s_0:=s_0(m_0)\). By Theorem~\ref{thm:tri} at \(\Delta_0\)
(with \(m'=m_0\)) there is \(s\ge s_0\) with \(a_s(\Delta_0)<1/(4M)\). By
Theorem~\ref{thm:cont-free}, \(a_s\) is continuous on \(J\), so \(a_s(\Delta)<1/(4M)\) on a
neighbourhood \(J'\subset J\) of \(\Delta_0\). For \(\Delta\in J'\), \(m_0\) is a lower bound
for \(m(\Delta)\), so Theorem~\ref{thm:tri} applies at \(X(\Delta)\) with the same \(s_0\),
and \(\Delta\in\cP\). The same argument with \(b_s\) gives the statement for \(\cN_1\).
\(\cN_2\cap\Du\) is the complement in \(\Du\) of two open sets.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cont}]
\(\cT\subset\cP\) gives \(\Delta_*\ge\Delta_\cT\). Suppose \(\Delta_*<\Dc\), so
\(\Delta_*\in\Iu\subset\Du\). If \(\Delta_*\in\cP\), Theorem~\ref{thm:open} gives
\((-\infty,\Delta_*+\varepsilon)\subset\cP\), contradicting the definition. If
\(\Delta_*\in\cN_1\), Theorem~\ref{thm:open} gives a left neighbourhood of \(\Delta_*\) in
\(\cN_1\), but it lies in \(\cP\). So \(\Delta_*\in\cN_2\), and Theorem~\ref{thm:tri} gives the
circuits. Monotonicity: for \(\Delta<\Delta_*\) and \(\beta\le\bc(\Delta)\),
\(\Psi^0_{\beta,\Delta}\ord\Psi^0_{X(\Delta)}\) \ref{in:mono}, and \(X(\Delta)\in\cP\), so the
zeros \(*\)-percolate; if occupied sites percolated at \((\beta,\Delta_*)\) with
\(\beta<\bc(\Delta_*)\), they would percolate at \(X(\Delta_*)\) by \ref{in:mono}. For \(L\):
\(a_s(\Delta_*)\ge1/(4M)\) for all \(s\ge s_0(m_0)\), and each \(a_s\) is continuous at
\(\Delta_*\) (Theorem~\ref{thm:cont-free}), so for every \(S\) there is \(\varepsilon\) with
\(a_s(\Delta)>1/(8M)\) for \(s_0\le s\le S\), \(|\Delta-\Delta_*|<\varepsilon\). The last item:
Theorem~\ref{thm:explicit} gives (P) when \(\theta(\bc)<1\), and
Theorem~\ref{thm:bridge}(c) gives (P) when \(2\kappa(\chi+\rho)<1\). The final sentence: if
\(\Delta'\in\cN_1\cap\Iu\) then \(\Delta_*\le\Delta'<\Dc\), so (ii) holds with \(\Delta_*<\Delta'\)
(\(\Delta_*\in\cN_2\), not \(\cN_1\)).
\end{proof}

\begin{remark}[Finite-size form]
For a compact \(K\subset\Iu\) put \(m_K:=\inf_Km\), positive because \(m\) is locally
bounded below on \(\Du\). If \(K\subset\cP\), then by Theorem~\ref{thm:tri},
Theorem~\ref{thm:cont-free} and compactness there is \(S_K\) such that every
\(\Delta\in K\) has \(a_s(\Delta)<1/(4M)\) for some \(s_0(m_K)\le s\le S_K\). Conversely such a
bound on \(K\) puts \(K\) in \(\cP\). So Corollary~\ref{cor:cont}(i) holds iff the first
scale at which \(a_s\) drops below \(1/(4M)\) is bounded on every compact subset of
\(\Iu\), and (ii) is its divergence at an interior point.
\end{remark}

\begin{remark}[No new range]
Corollary~\ref{cor:cont} does not add a single explicit \(\Delta\) to the set where the
zeros are known to \(*\)-percolate: that set is still \(\cT\). An open set that contains
the open half-line \(\cT\) need not contain \(\Delta_\cT\), and the proof gives no lower
bound on \(\Delta_*-\Delta_\cT\). What is gained is structural: a failure of the target on
\(\Iu\) cannot happen by a jump; it has to start at a point of type (N2).
\end{remark}

\subsection{Closedness is the target}

\begin{proposition}\label{prop:closed}
Let \(I'\subset\Du\) be an interval with \(I'\cap\cP\neq\emptyset\). The following are
equivalent.
\begin{enumerate}[label=(\roman*)]
\item \(\cP\cap I'\) is relatively closed in \(I'\).
\item \(I'\subset\cP\), i.e.\ the zeros \(*\)-percolate at every first-order point of \(I'\).
\item \(\cN_2\cap I'=\emptyset\).
\item \((\cN_1\cup\cN_2)\cap I'\), the set where alternative \textup{(N)} of
Theorem~\ref{thm:dich} holds, is relatively open in \(I'\).
\end{enumerate}
\end{proposition}

\begin{proof}
(ii)\(\Rightarrow\)(i), (iii), (iv) trivially. (i)\(\Rightarrow\)(ii): \(\cP\cap I'\) is open
(Theorem~\ref{thm:open}), closed and nonempty in the connected set \(I'\).
(iv)\(\Leftrightarrow\)(i): complements in \(I'\). (iii)\(\Rightarrow\)(ii): \(I'\) is then the
disjoint union of the open sets \(\cP\cap I'\) and \(\cN_1\cap I'\), the first nonempty.
\end{proof}

So the closedness half of a continuation argument is not an auxiliary lemma: on the
component it is the target itself, and the openness half reduces the target on \(\Iu\)
to (ML) of Section~\ref{sec:bearing}.

\subsection{The topology of \texorpdfstring{\(D\)}{D}}

\begin{proposition}\label{prop:topD}
\begin{enumerate}[label=(\alph*)]
\item \(D=\{m>0\}\) is open, contains \((-\infty,\Delta_\cT)\) and is contained in
\((-\infty,-\log4)\). For every \(\varepsilon>0\), \(\{m\ge\varepsilon\}\) is a closed subset of
\(\R\) contained in \(D\).
\item Every boundary point \(\Delta_e\) of \(D\) is a continuous critical point, and
\(m(\Delta)\to0\) as \(\Delta\to\Delta_e\). In particular the correlation length of the free
state diverges at the right end \(\Delta_1\) of the first-order component
\(I=(-\infty,\Delta_1)\), and at both ends of any other component of \(D\).
\item \(D\setminus\Du\) is relatively closed and nowhere dense in \(D\); it is empty under
Hypothesis \Hyp.
\item \(D\) is an interval iff \(\Delta_1\) is the only boundary point of \(D\). This is
GKP's uniqueness of the tricritical point and is \textbf{not proved here}.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Proposition~\ref{prop:Du}(a),(c), \ref{in:crit} and \cite[Theorem~1.4
(TriCrit)]{gkp}. (b) \(\Delta_e\notin D\) because \(D\) is open, so \(m(\Delta_e)=0\) by
Proposition~\ref{prop:Du}(a), and \(\limsup_{\Delta\to\Delta_e}m(\Delta)\le m(\Delta_e)\) by
upper semicontinuity. (c) Proposition~\ref{prop:Du}(b),(d). (d) An open subset of
\((-\infty,-\log4)\) containing a left half-line whose only boundary point is \(\Delta_1\)
is \((-\infty,\Delta_1)\).
\end{proof}

GKP note that it is unclear whether there is monotonicity along the critical line
\cite[p.~4]{gkp}. Strict decrease of \(\bc\) does not help with (d): it says that the
critical curve is the graph of a homeomorphism, so ``open in \(\Delta\)'' and ``open in
\(\beta\)'' agree, and that two distinct critical points are never comparable for the
product order. An interval argument would need a quantity that is monotone
\emph{along} the curve and decides between (ContCrit) and (DiscontCrit). The two-sided
slope bounds of \cite[Theorem~1]{pei-curve} come from comparisons along the
directions \((-c,1)\) and \((C,-1)\) in the \((\beta,\Delta)\) plane. So
\(X(\Delta_0+t)-X(\Delta_0)=(-st,t)\) with \(c\le s\le C\), which lies in neither the cone
above \(X(\Delta_0)\) (that needs \(s\le c\)) nor the cone below it (that needs \(s\ge C\)),
except on a boundary ray for the optimal constants, which nothing identifies. So
neither comparison is known to relate two critical points, and no domination between
the free measures at two nearby critical points is available. A re-entrant first-order arc \((\Delta_2,\Delta_3)\) with
\(\Delta_1<\Delta_2\) is consistent with everything proved here and in \cite{gkp}; by (b)
it would have \(m\to0\) at both ends.

\section{The explicit first-order range}\label{sec:explicit}

\subsection{Chessboard bound for plaquette patterns}

Let \(L\) be even, \(\mathbb T_L=(\Z/L\Z)^2\) the torus, and \(P_L\) the Blume--Capel
Gibbs measure on \(\mathbb T_L\) at any \((\beta,\Delta)\). A \emph{plaquette} is a
translate \(t+\{0,1\}^2\), \(t\in\mathbb T_L\).

\begin{lemma}\label{lem:chess}
For distinct plaquettes \(t_1,\dots,t_n\) and arbitrary patterns \(\pi_1,\dots,\pi_n\),
\[
  P_L(\text{the pattern on }t_j\text{ is }\pi_j\text{ for all }j)\le\prod_je^{-\beta k(\pi_j)} .
\]
\end{lemma}

\begin{proof}
\emph{Reflection positivity.} Let \(\vartheta\) be the reflection of \(\mathbb T_L\) in a
pair of lines of sites \(\{x_1\in\{c,c+L/2\}\}\), and \(\mathbb T^+\) a closed half. Write
\(-H=\beta\sum_{x\sim y}\sigma_x\sigma_y+\Delta\sum_x\sigma_x^2=A+\vartheta A\), where \(A\)
collects the edges and sites of \(\mathbb T^+\) not contained in the two lines, and half
of each edge and site term contained in them. This is the form required in
\cite[Corollary~5.4]{biskup} with no crossing terms, and the a priori measure is the
counting measure on \(\{-1,0,1\}\). So \(P_L\) is reflection positive for all
reflections through lines of sites, in both directions.

\emph{Chessboard estimate.} Apply \cite[Theorem~5.8]{biskup} in the form (5.35), with
\(B=1\), \(d=2\), and the definition (5.47) of \(z_L\): the probability in the lemma is
at most \(\prod_jz_L(\pi'_j)\), where \(\pi'_j\) is \(\pi_j\) or one of its mirror images,
and \(z_L(\pi)=P_L(\sigma=\sigma^\pi)^{1/L^2}\) for the configuration
\(\sigma^\pi(x)=\pi(x\bmod2)\), the simultaneous reflection of \(\pi\) into all plaquettes.
In \(\sigma^\pi\) one quarter of the sites carries each corner value and one quarter of
the \(2L^2\) edges carries each of the four edge pairs of \(\pi\). With \(S(\pi)\) the sum
of the four edge products and \(n(\pi)\) the number of nonzero corners,
\[
  P_L(\sigma=\sigma^\pi)=\frac{\exp\big(L^2[\beta S(\pi)/2+\Delta n(\pi)/4]\big)}{Z_L},\qquad
  Z_L\ge\max\big(1,e^{(2\beta+\Delta)L^2}\big),
\]
the lower bounds coming from the all-zero and all-plus configurations. Each corner
lies on two of the four edges, so \(k(\pi)=(n(\pi)-S(\pi))/2\) and
\(\beta S/2+\Delta n/4=-\beta k(\pi)+(2\beta+\Delta)n(\pi)/4\). With \(u=2\beta+\Delta\) and
\(n\le4\), \(un/4-\max(0,u)\le0\). Hence \(z_L(\pi)\le e^{-\beta k(\pi)}\), and \(k\) is
invariant under mirror images.
\end{proof}

Call a plaquette \emph{good} if its pattern is constant (all \(0\), all \(+\) or all
\(-\)) and \emph{bad} otherwise. Plaquettes are nn-adjacent when they share an edge.

\begin{lemma}\label{lem:paths}
For \(\beta\ge1\), a fixed plaquette \(t\) and \(n\ge1\),
\[
  P_L(\exists\text{ self-avoiding nn-path of }n\text{ bad plaquettes starting at }t)\le
  \tfrac{4\epsilon}{3}\,\theta^{n-1}.
\]
\end{lemma}

\begin{proof}
Fix the path \(t=t_1,\dots,t_n\). Sum Lemma~\ref{lem:chess} over all assignments of bad
patterns that agree on the shared edge of consecutive plaquettes (dropping the
other consistency constraints only enlarges the sum). Summing in the order
\(\pi_n,\pi_{n-1},\dots\), each step contributes at most
\[
  \max_{(x,y)}\sum_{(a,b):\,(x,y,a,b)\text{ non-constant}}
  \exp\big(-\beta[(x-y)^2+(a-b)^2+(x-a)^2+(y-b)^2]/4\big),
\]
the maximum over the two spin values on the shared edge, and the last sum, over
\(\pi_1\), contributes \(\epsilon\). For \((x,y)=(0,0)\) the sum is
\(6e^{-\beta/2}+2e^{-3\beta/2}\); for \((+,+)\) it is
\(3e^{-\beta/2}+2e^{-3\beta/2}+3e^{-2\beta}\); for \((0,+)\) it is
\(3e^{-\beta/2}+2e^{-\beta}+3e^{-3\beta/2}+e^{-5\beta/2}\); for \((+,-)\) it is at most
\(9e^{-3\beta/2}\); the rest follow by symmetry. For \(\beta\ge1\) (indeed
\(\beta\ge0.304\)) the maximum is \(\ell(\beta)\). There are at most \(4\cdot3^{n-2}\) paths
for \(n\ge2\).
\end{proof}

Both lemmas hold for every weak limit of the measures \(P_L\), since the events are
local.

\subsection{Geometry of good plaquettes}

Index plaquettes by their lower-left corner, so that they form a copy of \(\Z^2\). Let
\(\mu\) be a weak limit of torus measures at a point with \(\beta\ge1\) and \(\theta(\beta)<1\).

\begin{lemma}\label{lem:geom}
\(\mu\)-almost surely there is exactly one infinite \(*\)-cluster \(\mathcal G_\infty\) of
good plaquettes, and all its plaquettes carry the same constant
\(\varsigma\in\{0,+,-\}\). For every \(R\ge1\) the event
\begin{align*}
  W_R:={}&\{\text{no nn-path of bad plaquettes joins }\partial\Lambda_{R+1}\text{ to
  }\partial\Lambda_{2R}\}\\
  &\cap\{\text{every nn-circuit of bad plaquettes around the origin lies in }\Lambda_R\}
\end{align*}
has \(\mu(W_R)\ge1-\delta_R\), and on \(W_R\) there is a \(*\)-circuit of good plaquettes in
\(\Lambda_{2R}\setminus\Lambda_R\) around \(\Lambda_R\) that belongs to \(\mathcal G_\infty\).
\end{lemma}

\begin{proof}
Two \(*\)-adjacent plaquettes share a site, so \(*\)-adjacent good plaquettes carry the
same constant. By Lemma~\ref{lem:paths}: (i) there is almost surely no infinite
nn-path of bad plaquettes; (ii) an nn-circuit of \(n\) bad plaquettes around the origin
contains a plaquette \((j,0)\) with \(1\le j\le n\), so the probability that such a
circuit with at least \(N\) plaquettes exists is at most
\(\sum_{n\ge N}n\frac{4\epsilon}{3}\theta^{n-1}\to0\), and almost surely only finitely many
bad circuits surround the origin. A bad nn-path from \(\partial\Lambda_{R+1}\) to
\(\partial\Lambda_{2R}\) has at least \(R\) plaquettes and starts at one of \(8(R+1)\)
plaquettes; a bad circuit around the origin not contained in \(\Lambda_R\) has at least
\(2R\) plaquettes. This gives \(\mu(W_R^c)\le\delta_R\).

By (ii) there is \(N\) such that all bad circuits around the origin lie inside
\(\Lambda_N\). For \(R\ge N\) and every \(R'>R\), duality \ref{in:dual} in the annulus
\(\Lambda_{R'}\setminus\Lambda_R\) gives a good \(*\)-path from \(\partial\Lambda_{R+1}\) to
\(\partial\Lambda_{R'}\); by K\"onig's lemma an infinite good \(*\)-cluster exists. By (i)
and duality, for every \(R\) there is \(R'\) with a good \(*\)-circuit \(\Gamma\) in
\(\Lambda_{R'}\setminus\Lambda_R\) around \(\Lambda_R\). Any infinite good \(*\)-cluster meets
\(\Lambda_R\) for large \(R\) and contains a \(*\)-path from \(\Lambda_R\) to the outside of
\(\Gamma\). A \(*\)-path that passes from the inside of a \(*\)-circuit to its outside
either shares a plaquette with it or crosses it inside a \(2\times2\) block, whose four
plaquettes are mutually \(*\)-adjacent. So every infinite good \(*\)-cluster contains
\(\Gamma\): it is unique.

On \(W_R\), duality gives a good \(*\)-circuit \(\Gamma\) in \(\Lambda_{2R}\setminus\Lambda_R\)
around \(\Lambda_R\). For \(R'>2R\) there is no bad nn-circuit in \(\Lambda_{R'}\setminus\Lambda_R\)
around \(\Lambda_R\) (it would surround the origin without lying in \(\Lambda_R\)), so there is
a good \(*\)-path from \(\partial\Lambda_{R+1}\) to \(\partial\Lambda_{R'}\). It starts on, inside
or \(*\)-adjacent to \(\Gamma\): a non-corner \(z\in\partial\Lambda_{R+1}\) has an
nn-neighbour in \(\Lambda_R\), and the axial segment between them cannot cross \(\Gamma\),
so \(z\) is on or inside \(\Gamma\); a corner \(z\) outside \(\Gamma\) has both of its
\(\partial\Lambda_{R+1}\)-neighbours on \(\Gamma\), by the same argument applied to the
diagonal from \(z\) to \(\Lambda_R\), so it is \(*\)-adjacent to \(\Gamma\). The path ends
outside \(\Gamma\), and therefore is \(*\)-connected to \(\Gamma\). By K\"onig's lemma
\(\Gamma\) lies in an infinite good \(*\)-cluster, which is \(\mathcal G_\infty\).
\end{proof}

If \(\varsigma=0\), the plaquettes of \(\mathcal G_\infty\) are all-zero \(2\times2\) blocks. Two
\(*\)-adjacent blocks share a site and each block is nn-connected, so their union is an
infinite nn-connected set of zeros. On \(W_R\cap\{\varsigma=0\}\) this set contains a site of
\(\Lambda_{2R+1}\).

\subsection{The type is zero below the critical point}

\begin{lemma}\label{lem:type0}
Let \(\beta<\bc(\Delta)\). Then the Gibbs measure at \((\beta,\Delta)\) is unique and equals
\(\mu^0_{\beta,\Delta}\). If moreover \(\beta\ge1\) and \(\theta(\beta)<1\), the torus measures
converge to it, and \(\varsigma=0\) almost surely.
\end{lemma}

\begin{proof}
For \(\beta<\bc(\Delta)\) we have \(\mu^+(\sigma_0)=0\) (definition of \(\bc\) and
monotonicity of the magnetization in \(\beta\), \ref{in:crit}). The plus and minus
states are ordered and have equal one-site means, so a monotone coupling shows that
they coincide; every Gibbs measure lies between them (FKG, \ref{in:mix}), so the Gibbs
measure is unique. Every weak limit of torus measures is a Gibbs measure, hence equals
it. It equals \(\mu^0\), which is invariant under the spin flip, and it is mixing by
\cite[Lemma~9.2]{gkp}, since \(\varphi^0\ord\varphi^1\) and
\(\varphi^1[0\leftrightarrow\infty]=\mu^+(\sigma_0)=0\). \(\varsigma\) is a
translation-invariant function of the configuration, so it is almost surely constant,
and the spin flip maps \(\varsigma\) to \(-\varsigma\). Hence \(\varsigma=0\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:explicit}}

\begin{proof}[Proof of (a) and (b)]
Let \(\bc=\bc(\Delta)\) with \(\theta(\bc)<1\). For \(\beta<\bc\) close to \(\bc\) we have
\(\beta\ge1\) and \(\theta(\beta)<1\). For such \(\beta\), \(R\ge1\) and \(R''>2R+1\) let
\[
  E_{R,R''}:=\{\text{some site of }\Lambda_{2R+1}\text{ is joined to }\partial\Lambda_{R''}\text{
  by an nn-path of zeros}\}.
\]
By Lemmas~\ref{lem:geom} and~\ref{lem:type0}, \(\Psi^0_\beta(E_{R,R''})\ge1-\delta_R(\beta)\).
The event is local and decreasing in \(\psi\). For a finite box \(\Lambda\supset\Lambda_{R''}\),
\(\Psi^0_{\Lambda,\beta}\ord\Psi^0_\beta\) \ref{in:mono}, so
\(\Psi^0_{\Lambda,\beta}(E_{R,R''})\ge1-\delta_R(\beta)\). The finite-volume measure is continuous
in \(\beta\), and \(\delta_R\) is continuous in \(\beta\); let \(\beta\uparrow\bc\), then
\(\Lambda\uparrow\Z^2\), then \(R''\to\infty\) (K\"onig's lemma):
\begin{multline*}
  \mu^0_{\bc,\Delta}(\text{some site of }\Lambda_{2R+1}\text{ is joined to infinity by an
  nn-path of zeros})\\
  \ge1-\delta_R(\bc)\to1\quad(R\to\infty).
\end{multline*}
This is (b). An infinite nn-cluster of zeros lies in an infinite \(\{0,-\}\) cluster, so
\(m_+>0\) by (Perc) \ref{in:perc}, which is (a).
\end{proof}

The passage \(\beta\uparrow\bc\) uses only monotonicity of the vertex marginal in finite
volume, so no left-continuity of the free state at \(\bc\) is needed.

\begin{proposition}[Lower bound on the critical curve]\label{prop:energy}
If \(16e^\Delta(2\cosh\beta)^2<1\), then \(\mu^+_{\beta,\Delta}(\sigma_0)=0\), hence
\(\beta\le\bc(\Delta)\). Equivalently, \(\bc(\Delta)\ge\beta\) whenever
\(\Delta<-\log16-2\log(2\cosh\beta)\).
\end{proposition}

The proof, a cluster-energy bound against the plus boundary, is in
Appendix~\ref{app:energy}.

\begin{proof}[Proof of Theorem~\ref{thm:explicit}(c)]
If \(\Delta<-\log16-2\log(2\cosh5.79)\), Proposition~\ref{prop:energy} gives
\(\bc(\Delta)\ge5.79\), and \(\theta(\bc(\Delta))\le\theta(5.79)<1\).
\end{proof}

\begin{remark}\label{rem:explicit}
(1) \emph{Sharper constants.} Replacing the bound \(\ell^{n-1}\) of
Lemma~\ref{lem:paths} by the growth rate of the non-backtracking transfer matrix on
(bad pattern, direction) states, a \(312\times312\) nonnegative matrix, the condition
becomes the existence of a positive vector \(v\) with \(T_\beta v\le\theta'v\), \(\theta'<1\).
A floating-point computation finds spectral radius \(1\) at \(\beta\approx4.887\) and
\(\theta'\approx0.9932\) at \(\beta=4.9\); with Proposition~\ref{prop:energy} this would cover
\(\Delta\le-12.58\). This is not interval-verified, and we do not claim it.
(2) \emph{The natural hypothesis is on \(\bc(\Delta)\).} Since the first-order curve
satisfies \(\Delta\approx-2\bc(\Delta)\) at low temperature, the true extent of
\(\bc(\Delta)\ge5.79\) is about \(\Delta\lesssim-11.6\); Proposition~\ref{prop:energy} loses
\(\log16\approx2.8\). The range is still far from the numerically located tricritical
point (\(\Delta\approx-3.23\), \(\beta\approx1.64\), \cite[Remark~1.3]{gkp}).
(3) \emph{Occupied clusters.} In this regime the alternative of Theorem~\ref{thm:tri} is
(P). The same Peierls bound should give exponential decay of \(a_s\); this is not
written out and not needed here.
\end{remark}

\subsection{A Pirogov--Sinai tail}

\begin{proposition}\label{prop:ps}
There is \(\Delta_{\mathrm{PS}}\in\R\) such that for every \(\Delta\le\Delta_{\mathrm{PS}}\) the
critical free state contains an infinite \emph{nearest-neighbour} vacancy path almost
surely, and \(m_+>0\). At each such point there are \(c,C>0\) such that
\(\mu^0\big(\Lambda_{n+1}\conn{0,\nn}\infty\big)\ge1-Cn^2e^{-cn}\).
\end{proposition}

Theorem~\ref{thm:explicit} makes the range explicit; Proposition~\ref{prop:ps} adds a
non-explicit exponential rate at each point of its tail.

\begin{proof}
Use the Pirogov--Sinai coordinates \(\beta=2t\), \(\Delta=t(\lambda-4)\) of
\cite[\S3.4]{gkp}. For sufficiently large \(t\), the zero-field coexistence point
\(\lambda_0(t)\) has three stable translation-invariant extremal states, labelled
\(0,+,-\) \cite[Theorem~7.41]{fv}, distinguished by their ground-state densities; the
ordered ones are spin-flip partners with nonzero, opposite magnetizations. At
coexistence GKP identify \(\bc(t(\lambda_0(t)-4))=2t\) with \(m_+>0\) \cite[\S3.4]{gkp}.
The root \(\lambda_0(t)\) is continuous in \(t\) for large \(t\) and tends to zero: the
truncated pressures of the plus and zero phases are continuous in both variables
(locally uniform surface-to-volume error \cite[(7.54)]{fv}, the stability bound
\cite[(7.65)]{fv} and the uniform class limit \cite[(7.92)]{fv}), and their difference
changes sign across its unique zero with positive \(\lambda\)-slope
\cite[(7.94)--(7.96)]{fv}, with corrections that vanish as \(t\to\infty\). So
\(F(t)=t(\lambda_0(t)-4)\) is continuous on \([T,\infty)\) for large \(T\) and tends to
\(-\infty\), and by the intermediate value theorem its image contains
\((-\infty,F(T)]\). Put \(\Delta_{\mathrm{PS}}=F(T)\).

At such a point, \(\mu^0\) is mixing \cite[Corollary~9.3]{gkp} and invariant under the
spin flip. Every translation-invariant Gibbs state at coexistence is a mixture of the
three stable ones \cite[Theorem~7.46]{fv}. Ergodicity of \(\mu^0\) concentrates the
mixture on one state, and spin-flip symmetry selects the zero phase.
\cite[Theorem~7.44]{fv} for that phase gives a surrounding zero set connected to
infinity by a nearest-neighbour zero path; its proof \cite[pp.~372--373]{fv} bounds the
failure probability of the event \(E_{n,0}\) by \(|B(n)|(2e^{-\tau'n}+e^{-\tau''n})\) in
dimension two, and on \(E_{n,0}\) a nearest-neighbour zero path reaches infinity from
the exterior vertex boundary of \(B(n)=\Lambda_n\), which lies in \(\Lambda_{n+1}\). This proves
the quantitative bound and the almost-sure assertion. An infinite nn-cluster of zeros
lies in an infinite \(\{0,-\}\) cluster, consistent with \(m_+>0\).
\end{proof}

\section{The bridge expansion}\label{sec:bridge}

Here \((\beta,\Delta)\) is arbitrary and the notation is that of
Theorem~\ref{thm:bridge}. The identity \(\tau=\mu^0(\sigma\sigma)\) is \ref{in:es} in finite
volume and passes to the limit by \ref{in:mono}. \(C^\occ_x\) denotes the occupied
nn-cluster of \(x\).

\begin{lemma}[Conditioning on a cluster]\label{lem:condclus}
Let \(\nu\in\Mc\) on \(\Lambda'\), \(u\in\Lambda'\), and \(C\subset\Lambda'\) connected with \(u\in C\).
Conditionally on \(\{\cK_u=C\}\), the restriction of \((\psi,\omega)\) to \(\Lambda'\setminus C\)
has a law \(\nu_C\in\Mc\) on \(\Lambda'\setminus C\), with fugacities \(\lambda_yr^{n_y(C)}\), where
\(n_y(C)\) is the number of neighbours of \(y\) in \(C\).
\end{lemma}

\begin{proof}
\(\{\cK_u=C\}\) says: \(C\) is occupied, the open edges inside \(C\) connect \(C\), and every
edge between \(C\) and \(\Lambda'\setminus C\) is closed. On this event the weight factorises.
Edges inside \(C\) and the factor \(2\) for the cluster \(C\) form one factor depending on
\(\omega|_C\) only. An edge between \(x\in C\) and an occupied \(y\notin C\) lies in \(E_\psi\)
and is closed, so it contributes \(r\); this multiplies the fugacity of \(y\) by
\(r^{n_y(C)}\). The remaining clusters are exactly the clusters of the restricted
configuration.
\end{proof}

\begin{lemma}[Bridge cost]\label{lem:bridgecost}
In the situation of Lemma~\ref{lem:condclus} let \(b\in\Lambda'\setminus C\) be adjacent to \(C\),
and let \(\nu_C^b\in\Mc\) be the measure on \(\Lambda'\setminus C\) with the fugacities of \(\nu_C\)
except that the fugacity of \(b\) is \(\lambda_b\) instead of \(\lambda_br^{n_b(C)}\). Then for
every event \(F\subset\{\psi_b=1\}\), \(\nu_C(F)\le\kappa\,\nu_C^b(F)\).
\end{lemma}

\begin{proof}
Put \(n=n_b(C)\ge1\) and \(q=\nu_C^b(\psi_b=1)\). Reweighting by \(r^{n\psi_b}\) gives
\(\nu_C(F)=r^n\nu_C^b(F)/(1-(1-r^n)q)\). By Lemma~\ref{lem:dom}, \(q\le\varphi^0(\psi_0=1)=\rho\).
The map \(t\mapsto t/(1-(1-t)\rho)\) is increasing on \((0,1]\), and \(r^n\le r\).
\end{proof}

\begin{lemma}[Chains]\label{lem:chains}
Suppose \(u\) and \(v\) are occupied and joined by an occupied nn-path. Then there are
\(k\ge0\) and nearest-neighbour pairs \((x_1,y_1),\dots,(x_k,y_k)\) such that the FK
clusters \(\cK^0=\cK_u\), \(\cK^i=\cK_{y_i}\) (\(1\le i\le k\)) are pairwise distinct,
\(x_i\in\cK^{i-1}\) for \(1\le i\le k\), and \(v\in\cK^k\).
\end{lemma}

\begin{proof}
Let \(u=z_0,z_1,\dots,z_n=v\) be the path. Let \(i_0\) be the last index with
\(z_{i_0}\in\cK_u\). If \(i_0=n\), take \(k=0\). Otherwise put \(x_1=z_{i_0}\),
\(y_1=z_{i_0+1}\), let \(i_1\) be the last index with \(z_{i_1}\in\cK_{y_1}\), and continue.
Because each step uses the last visit, the path never returns to an earlier cluster,
so the clusters are distinct.
\end{proof}

Write \(D_k(u;x_1,y_1;\dots;x_k,y_k;v)\) for the event described in
Lemma~\ref{lem:chains} for given pairs.

\begin{proof}[Proof of Theorem~\ref{thm:bridge}(a)]
\emph{Claim.} For every \(\nu\in\Mc\), every \(k\ge0\) and all sites,
\[
  \nu(D_k(u;x_1,y_1;\dots;x_k,y_k;v))\le\kappa^k\tau(u,x_1)\tau(y_1,x_2)\cdots\tau(y_k,v).
\]
Induction on \(k\). For \(k=0\) the event is \(\{u\leftrightarrow v\}\), which is increasing,
so Lemma~\ref{lem:dom} gives \(\nu(u\leftrightarrow v)\le\tau(u,v)\). For \(k\ge1\) decompose
over the value \(C\) of \(\cK_u\), with \(x_1\in C\) and \(y_1\notin C\). On \(\{\cK_u=C\}\) the
event \(D_k\) is the event \(D_{k-1}(y_1;x_2,y_2;\dots;v)\) for the configuration
restricted to \(\Lambda'\setminus C\), which is contained in \(\{\psi_{y_1}=1\}\). By
Lemmas~\ref{lem:condclus} and~\ref{lem:bridgecost} and the induction hypothesis for
\(\nu_C^{y_1}\in\Mc\),
\begin{align*}
  \nu(D_k)&=\sum_C\nu(\cK_u=C)\,\nu_C(D_{k-1})\le\kappa\sum_C\nu(\cK_u=C)\,\nu_C^{y_1}(D_{k-1})\\
  &\le\kappa^k\tau(y_1,x_2)\cdots\tau(y_k,v)\sum_{C\ni x_1}\nu(\cK_u=C),
\end{align*}
and the last sum is \(\nu(u\leftrightarrow x_1)\le\tau(u,x_1)\). This proves the claim.

Now take \(\nu=\varphi^0_\Lambda\) for a box \(\Lambda\). By Lemma~\ref{lem:chains} and a union
bound, the \(\varphi^0_\Lambda\)-probability that \(u\) and \(v\) are joined by an occupied
nn-path inside \(\Lambda\) is at most the right side of (a). The event that they are joined
inside a fixed box \(\Lambda_R\) is local and increasing in \(\psi\); let \(\Lambda\uparrow\Z^2\) and
then \(R\to\infty\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bridge}(b)]
Summing (a) over \(v\) and over the four choices of each \(y_i\) gives the bound
\(\chi/(1-4\kappa\chi)\). To get the stated constant, count boundary edges instead. For
a finite connected \(C\subset\Z^2\) let \(\partial_eC\) be the set of ordered pairs \((x,y)\)
with \(x\in C\), \(y\notin C\), \(x\sim y\). Since \(C\) spans at least \(|C|-1\) edges,
\(|\partial_eC|\le4|C|-2(|C|-1)=2|C|+2\).

For \(\nu\in\Mc\) and a site \(u\) let
\(S_k(\nu,u)=\sum_v\sum_{\text{pairs}}\nu(D_k(u;x_1,y_1;\dots;v))\), and let \(S_k\) be its
supremum over \(\nu\) and \(u\). As in the proof of (a),
\begin{align*}
  S_k(\nu,u)&=\sum_C\nu(\cK_u=C)\sum_{(x_1,y_1)\in\partial_eC}\sum_v\sum\nu_C(D_{k-1}(y_1;\dots;v))\\
  &\le\kappa\,S_{k-1}\,\nu\big[(2|\cK_u|+2)\ind\{\psi_u=1\}\big].
\end{align*}
The function \((2|\cK_u|+2)\ind\{\psi_u=1\}\) is increasing, so by Lemma~\ref{lem:dom} its
\(\nu\)-mean is at most \(2\chi+2\rho\). Also \(S_0(\nu,u)=\nu|\cK_u|\le\chi\). Hence
\(S_k\le\chi(2\kappa(\chi+\rho))^k\), and \(\sum_vG(0,v)\le\sum_kS_k\) as in (a). For the
parenthetical remark: \(4\kappa\chi<1\) reads \(4r\chi<1-(1-r)\rho\), which follows from
\(\chi(1+3r)<1\) because \(\rho\le\chi\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bridge}(c)]
Let \(R(\cK_u)\) be the \(\ell^\infty\)-radius of \(\cK_u\) around \(u\). For \(0\le\delta<m\) put
\[
  A_\delta=\varphi^0\big[(2|\cK_0|+2)e^{\delta(R(\cK_0)+1)}\ind\{\psi_0=1\}\big],\qquad
  B_\delta=\sum_ve^{\delta\|v\|_\infty}\tau(0,v).
\]
Both are finite:
\(\varphi^0[R(\cK_0)\ge R]\le\sum_{x\in\partial\Lambda_R}\tau(0,x)\le8RCe^{-mR}\) and
\(|\cK_0|\le(2R(\cK_0)+1)^2\). By dominated convergence \(A_\delta\to2\chi+2\rho\) and
\(B_\delta\to\chi\) as \(\delta\downarrow0\). Choose \(\delta>0\) with \(\kappa A_\delta<1\).

Repeat the proof of (b) with the weight \(e^{\delta\|v-u\|_\infty}\) inserted. Along a
chain, \(\|v-u\|\le(\|x_1-u\|+1)+\|v-y_1\|\), and
\(\sum_{(x,y)\in\partial_eC}e^{\delta(\|x-u\|+1)}\le(2|C|+2)e^{\delta(R(C)+1)}\), which is an
increasing function of the configuration. So the weighted sums satisfy
\(S_k^\delta\le\kappa A_\delta S_{k-1}^\delta\) and \(S_0^\delta\le B_\delta\), whence
\[
  \sum_ve^{\delta\|v\|_\infty}G(0,v)\le B_\delta/(1-\kappa A_\delta)=:C'<\infty.
\]
An occupied path from \(\Lambda_s\) to \(\partial\Lambda_{2s}\) joins some \(x\in\partial\Lambda_s\) to
some \(y\in\partial\Lambda_{2s}\), so \(a_s\le(8s)(16s)C'e^{-\delta s}\). In particular
\(a_s<1/(4M)\) for some \(s\ge s_0\), and Proposition~\ref{prop:onescale}, whose hypothesis
is the assumed exponential decay of \(\tau\) (Remark~\ref{rem:scope}), gives the infinite
\(*\)-cluster of zeros.
\end{proof}

Corollary~\ref{cor:bridge} follows, since \(\tau\) decays exponentially at first-order
points \ref{in:crit}.

\begin{remark}\label{rem:bridge}
(1) \emph{Where the hypothesis should hold.} Deep in the first-order regime one expects
\(\rho\approx\chi\approx2e^\Delta\), and then the criterion holds with a large margin; we do
not prove this. It fails near any point where \(\chi\) is large, in particular near a
tricritical point, where \(\chi\to\infty\) is expected. Theorem~\ref{thm:bridge} gives no
explicit \(\Delta\)-range by itself, because no explicit bound on \(\chi\) at first-order
points is available outside the regime of Theorem~\ref{thm:explicit}.
(2) \emph{Why it is not sharp.} The bound ignores that bridges from one cluster can lead
back to clusters already explored, and it uses the worst-case density \(\rho\) in \(\kappa\).
The true condition for (P) is that the graph of FK clusters linked by bridges does not
percolate; \(2\kappa(\chi+\rho)<1\) is its first-moment (branching) bound.
(3) The chain bound (a) does not use planarity; only the last step of (c) does.
\end{remark}

\section{Obstructions}\label{sec:obstr}

\subsection{Soft properties do not imply vacancy percolation}

The properties of \(\mu^0\) at a first-order point that are available without
quantitative input are: automorphism invariance, mixing, finite energy, FKG for the
spin order, FKG for the occupation field, spin-flip symmetry, nn-percolation of
\(\{0,-\}\) and of \(\{0,+\}\), and no \(*\)-percolation of \(+\) or of \(-\)
(Theorem~\ref{thm:dich}(a)).

\begin{proposition}\label{prop:soft}
These properties do not imply percolation of the zeros: the i.i.d.\ field with
\(P(\sigma_x=0)=\varepsilon\), \(P(\sigma_x=\pm1)=(1-\varepsilon)/2\) has all of them and no
percolation of zeros, rigorously in a triangular-lattice analogue (which uses that
lattice's self-matching adjacency in place of the (nn,\,\(*\)) pair) for every
\(\varepsilon\in(0,1/2)\), and on \(\Z^2\) with the (nn,\,\(*\)) pair for
\(\varepsilon\in(2\pc-1,1-\pc)\approx(0.186,0.407)\), given the numerical value
\(\pc\approx0.5927\) of the nn site threshold. Occupied nn-circuits give no boundary
condition comparable to free or plus: conditionally on occupation alone they are not a
Markov boundary for \(\psi\), and conditionally on their spins they impose a mixed
\(\pm\) boundary condition. So the circuit-conditioning proof of
\cite[Proposition~9.1]{gkp} does not adapt.
\end{proposition}

\begin{proof}
The i.i.d.\ field is automorphism invariant, mixing, has finite energy, is FKG for both
orders (a product measure) and is flip symmetric. On the triangular lattice, which is
its own matching lattice and has site threshold \(1/2\) \cite{kesten82}, every
\(\varepsilon\in(0,1/2)\) gives percolation of \(\{0,-\}\) and of \(\{0,+\}\) (density
\((1+\varepsilon)/2>1/2\)), no percolation of \(+\) or \(-\) (density \((1-\varepsilon)/2<1/2\)),
percolation of the occupied sites (density \(1-\varepsilon>1/2\)) and no percolation of
zeros (density \(\varepsilon<1/2\)). On \(\Z^2\) the conditions are \((1+\varepsilon)/2>\pc\)
for \(\{0,\pm\}\) (nn), \((1-\varepsilon)/2<1-\pc\) for \(\pm\) (\(*\); \(\pc^*=1-\pc\)
\cite{russo}), \(1-\varepsilon>\pc\) for the occupied sites and \(\varepsilon<1-\pc\) for the
zeros (\(*\)), which give \(\varepsilon\in(2\pc-1,1-\pc)\). This interval is nonempty only
because \(\pc<2/3\), which is numerically certain but not covered by the rigorous upper
bounds we know of; so on \(\Z^2\) the example is numerical.

For the second statement: in GKP's proof of (Perc) the absence of \(\{0,-\}\) percolation
produces \(*\)-circuits of \(+\) spins, and a \(*\)-circuit of a fixed spin value is a Markov
boundary for a nearest-neighbour model. If the zeros do not \(*\)-percolate, what is
produced instead is an nn-circuit of occupied sites with unknown signs. Given only \(\psi\),
such a circuit is not a Markov boundary for \(\psi\), because the Ising partition function
of the occupied graph does not factorise across it. Given its spins, it is a Markov
boundary for the spin model, but with a mixed \(\pm\) boundary condition on a ring, which
is not FKG-comparable to free or plus. In FK terms the ring is not wired: by
Theorem~\ref{thm:dich}(d) it is entirely open with probability at least \((\tanh\beta)^L\)
conditionally on occupation, and in case (N) it is cut into FK pieces. The vertex
marginal inside does dominate the free one (Lemma~\ref{lem:dom}), but that is the wrong
direction for a contradiction with \(\mu^0\neq\mu^+\).
\end{proof}

A proof of the second direction of the Question must therefore use the Gibbs structure
beyond these properties. Theorem~\ref{thm:dich} uses exponential decay of \(\tau\) only
through the one-scale recursion, which both alternatives satisfy; the i.i.d.\ field
even has \(\tau(0,x)=0\) for \(x\neq0\).

\subsection{The universal constant is not a lever}

(N) at a point gives occupied circuits with probability at least \(\cs\) at every scale
\(s\ge s_0\), and by Theorem~\ref{thm:cont-free} this persists, scale by scale, under small
changes of \(\Delta\): for every \(S\) there is a neighbourhood on which the circuit
probabilities at all scales \(s_0\le s\le S\) are at least \(\cs/2\). But (N) is a statement
about all scales and has no one-scale criterion; its sub-case (N1) has one
(\(b_s<1/(4M)\)), and no one-scale criterion for (N2) follows from the structural inputs.
A sequence in \(\cP\) converging to an (N2) point is exactly a sequence along which
circuits persist up to a scale \(L\to\infty\) and then disappear.

\begin{proposition}\label{prop:iid-family}
Let \(\nu_\varepsilon\), \(\varepsilon\in(0,1)\), be the i.i.d.\ field on \(\Z^2\) with
\(\nu_\varepsilon(\sigma_x=0)=\varepsilon\), \(\nu_\varepsilon(\sigma_x=\pm1)=(1-\varepsilon)/2\). It
satisfies every input of Theorems~\ref{thm:tri}, \ref{thm:open} and
Corollary~\ref{cor:cont} (with the conclusion of Theorem~\ref{thm:cont-free} replaced by the
trivial continuity of \(\varepsilon\mapsto\nu_\varepsilon(A)\)): it is automorphism invariant,
mixing, has finite energy, is FKG for the spin order and for \(\psi\), is spin-flip
symmetric, has \(\tau\equiv0\) off the diagonal (so \eqref{eq:brec} holds with zero error and
every \(s_0\)), and satisfies the hypotheses of \cite[Theorem~1]{kst}. With \(\pc\) the nn
site threshold of \(\Z^2\), its alternatives are \(\cP=\{\varepsilon>1-\pc\}\),
\(\cN_1=\{\varepsilon<1-\pc\}\) and \(\cN_2=\{1-\pc\}\). So \(\cP\) is open and not closed, and the
first exit point is of type (N2) with all the properties of Corollary~\ref{cor:cont}(ii)
that do not mention \(\bc\) or \(\chi\).
\end{proposition}

\begin{proof}
The listed properties are those of a product measure, and \(\varepsilon\mapsto\nu_\varepsilon(A)\)
is a polynomial for local \(A\). Theorems~\ref{thm:tri}, \ref{thm:open} and
Corollary~\ref{cor:cont} use only these inputs (the continuity of
Theorem~\ref{thm:cont-free} being replaced as stated), so they hold for the family
verbatim, with the same constants. The zeros form site percolation of density \(\varepsilon\)
with \(*\)-adjacency, whose threshold is \(\pc^*=1-\pc\) \cite{russo}; the occupied sites
form nn site percolation of density \(1-\varepsilon\). Neither percolates at its threshold
(see \cite{kesten82,grimmett}). So the zeros percolate iff \(\varepsilon>1-\pc\), the occupied
sites iff \(\varepsilon<1-\pc\), and at \(\varepsilon=1-\pc\) neither does.
\end{proof}

So a proof of (ML) must use a property of the Blume--Capel free state that this family
lacks. The only such inputs available at present are quantitative:
Theorem~\ref{thm:bridge} (bridges) and Theorem~\ref{thm:explicit} (Peierls). The statement
is about the method, not about the model: it does not say that an (N2) point exists.

\subsection{The mechanism that has to be controlled}

The \(*\)-clusters of zeros are the non-trivial faces of the occupied graph
\((V_\psi,E_\psi)\): a zero merges the four unit faces around it, and two zeros merge their
faces exactly when they are \(*\)-adjacent. So the second direction of the Question says
that the occupied graph has an infinite face. Under \(\varphi^0\) at a first-order point the
dual configuration \(\omega^*\) (a dual edge is open iff the primal edge is not open) has a
dual circuit in \(\Lambda_{2n}\setminus\Lambda_n\) with probability at least \(1-e^{-tn}\)
\cite[Lemma~6.14]{gkp}. A dual edge is open for one of two reasons: the primal edge has a
vacant endpoint, or it is a closed edge between two occupied sites. Dual paths that use
only edges of the first kind are exactly \(*\)-paths of zeros. An edge of the second kind
between different FK clusters (a bridge) has conditional probability
\(2(1-p)/(2-p)=2e^{-2\beta}/(1+e^{-2\beta})\) given everything else. The target is that dual
connectivity to infinity survives the removal of the edges of the second kind.
Theorem~\ref{thm:bridge} controls the bridges in first moment; near a tricritical point the
FK clusters are large and have many bridges, and a first-moment bound cannot work.

Other routes fail for identifiable reasons. Sandwiching \(\Psi^0\) between Ising lattice
gases fails because the worst-case one-site environment is the ordered phase, which
cannot see the free phase at coexistence. Monotone comparison in \((\beta,\Delta)\) fails
because the free state at a critical point is the increasing limit of the unique states
below it, so it has the fewest zeros among them, and any point with more occupation is
supercritical. Finite-volume criteria fail because occupied-arm events are increasing in
\(\psi\) and \(\mu^0\) is the minimal state, so upper bounds need free-like boundary
conditions, for which monotonicity goes the wrong way; this is why the one-scale test
needs mixing and why \(s_0\) depends on the decay rate. Monotonicity of \(a_s\) along the
critical curve is not available (Section~\ref{sec:line}, after
Proposition~\ref{prop:topD}). Theorem~\ref{thm:dich}(d) gives a lower bound on the length of
occupied circuits that is linear in \(s\), whereas a circuit in that annulus may have up to
order \(s^2\) edges, so no contradiction arises. Inside \(*\)-circuits of zeros in case (N2)
the law is exactly a free finite-volume measure, which gives a renewal structure but no
inequality between scales: the i.i.d.\ family has it too.

\appendix

\section{The conditional part of Proposition~\ref{prop:Du} and Hypothesis \texorpdfstring{\Hyp}{(U)}}\label{app:U}

\subsection{Further inputs}

\begin{enumerate}[label=(I\arabic*),ref=(I\arabic*),leftmargin=3em,start=13]
\item\label{in:fe} \emph{Finite energy, explicit form.} For any finite \(\Lambda\), boundary
condition, edge set \(F\) and event \(A\) that does not depend on \(\omega|_F\):
\(\varphi[A]\le(1-p)^{-|F|}\varphi[A\cap\{\omega|_F\equiv0\}]\). Indeed, closing an open edge keeps
\(\psi\), removes a factor \(p/(1-p)\) and does not decrease the number of clusters, so the
weight is multiplied by at least \((1-p)/p\); hence
\(\varphi[A,\omega_e=1]\le(p/(1-p))\varphi[A,\omega_e=0]\); induct on \(F\). This is the
quantitative form of \cite[Proposition~2.10]{gkp}.
\item\label{in:strip} \emph{Strip densities} \cite[Definition~6.2, p.~25]{gkp}:
\(p_n:=\limsup_{\alpha\to\infty}f_n(\alpha)^{1/\alpha}\) with
\(f_n(\alpha):=\varphi^0_{[0,\alpha n]\times[-n,2n]}[H_{[0,\alpha n]\times[0,n]}]\). On p.~26 of
\cite{gkp}: \(p_m\ge p_n^{m/n}\) for \(m\ge n\); \(p_n\ge e^{-c'n}\) by finite energy; and, when
neither (SubCrit) nor (SupCrit) occurs, either (i) \(\inf p_n>0\) and \(\inf q_n>0\), or
(ii) \(p_n,q_n\le e^{-cn}\) on \(9\N\); (i) implies (ContCrit) and (ii) implies
(DiscontCrit) (proof of \cite[Proposition~6.1]{gkp}, pp.~26--28). By
\cite[Lemma~6.4]{gkp}, at such \((p,a)\) there is \(C\) with
\(p_{3n}\le k^Cp_n^{3-9/k}\) for integers \(k\ge2\) and \(n\in9\N\) (GKP's integer parameter is
called \(\lambda\) there). In the proof of \cite[Lemma~6.14]{gkp}, pp.~37--38:
\(\varphi^0_{\Lambda_{4n}}[H_{[-2n,-n]\times[-2n,2n]}]\le(4n+1)^2p_{4n}^{1/4}\), valid at every
\((p,a)\).
\end{enumerate}

\subsection{Proof of Proposition~\ref{prop:Du}(d)}

Assume \Hyp, let \(\Delta_0\in D\), and let \(J\ni\Delta_0\) be a bounded open interval in \(D\)
on which Lemma~6.4 of \cite{gkp} holds with one constant \(C\). All quantities below are
evaluated at \(X(\Delta)\), \(\Delta\in J\); the constants \(c_1,c_2,\dots\) depend on \(J\)
only.

\emph{Step 1 (\(p_n\) is upper semicontinuous in the parameters).} Fix \(n\), \(\alpha_0\) with
\(\alpha_0n\in\N\), and a long strip \(\Omega=[0,\alpha n]\times[-n,2n]\). Cut \(\Omega\) into
\(j=\lfloor(\alpha n+1)/(\alpha_0n+1)\rfloor\) consecutive pieces of width \(\alpha_0n\), separated
by single columns of horizontal edges, plus a remainder; let \(F\) be the set of cut
edges, \(|F|\le(j+1)(3n+1)\). A horizontal crossing of \([0,\alpha n]\times[0,n]\) contains a
horizontal crossing \(H^{(i)}\) of the middle third of every piece, and these events do
not depend on \(\omega|_F\). By \ref{in:fe},
\(f_n(\alpha)\le(1-p)^{-|F|}\varphi^0_\Omega[\bigcap_iH^{(i)}\cap\{\omega|_F\equiv0\}]\). Condition
on \(\omega|_F\equiv0\) and on the whole configuration outside piece \(i\): no open edge
leaves piece \(i\), so, as in Lemma~\ref{lem:fv}, the law in piece \(i\) is in \(\Mc\) and is
dominated by the free measure of piece \(i\) (Lemma~\ref{lem:dom}), under which \(H^{(i)}\)
has probability \(f_n(\alpha_0)\). Doing this for \(i=j,j-1,\dots,1\) in turn,
\[
  f_n(\alpha)\le\big[(1-p)^{-(3n+1)}f_n(\alpha_0)\big]^j(1-p)^{-(3n+1)}.
\]
Taking \(\alpha\)-th roots and \(\alpha\to\infty\):
\(p_n\le g_{n,\alpha_0}:=\min\{1,(1-p)^{-(3n+1)}f_n(\alpha_0)\}^{1/(\alpha_0+1/n)}\). Conversely
\(\limsup_{\alpha_0\to\infty}g_{n,\alpha_0}\le p_n\) by the definition of \(p_n\). So
\(p_n=\inf_{\alpha_0}g_{n,\alpha_0}\) is an infimum of continuous functions of \((p,a)\): it is
upper semicontinuous, and \(\Delta\mapsto p_n(X(\Delta))\) is upper semicontinuous by
\ref{in:curve}.

\emph{Step 2 (uniform exponential decay of \(p_n\)).} By \ref{in:strip} with \(k=n\):
\(p_{3n}\le n^Cp_n^3\cdot p_n^{-9/n}\le c_1n^Cp_n^3\) for \(n\in9\N\), where \(c_1=e^{9c'}\) and
\(p_n\ge e^{-c'n}\) with \(c'\) uniform on the bounded interval \(J\): a fixed straight path
of \(\alpha n\) edges is occupied and open with probability at least \(\eta^{2\alpha n+1}\),
\(\eta>0\) being the least one-site and one-edge conditional probability over the finitely
many local environments, a continuous function of \((p,a)\) \cite[Proposition~2.10]{gkp}.
Put \(P_n:=c_2n^Cp_n\) with \(c_2\ge1\) and \(c_2^2\ge3^Cc_1\); then \(P_{3n}\le P_n^3\). At
\(\Delta_0\), alternative (ii) of \ref{in:strip} holds (alternative (i) would give
(ContCrit)), so \(P_n(\Delta_0)\to0\) along \(9\N\). Fix \(n_1\in9\N\) with \(P_{n_1}(\Delta_0)<1/2\).
By Step~1 there is an open \(J'\ni\Delta_0\) in \(J\) with \(P_{n_1}(\Delta)<3/4\) on \(J'\). Then
\(P_{3^kn_1}(\Delta)\le(3/4)^{3^k}\), that is, \(p_n\le e^{-c_3n}\) along \(n=3^kn_1\) with
\(c_3=\log(4/3)/n_1\), and by \(p_m\le p_{m'}^{m/m'}\) for \(m\le m'\) \ref{in:strip},
\(p_m(\Delta)\le e^{-c_3m}\) for all \(m\ge n_1\) and \(\Delta\in J'\).

\emph{Step 3 (from strips to the plane).} Put \(v_k:=\varphi^0[\Lambda_k\leftrightarrow\partial\Lambda_{2k}]\)
and \(\varepsilon_k:=\varphi^0_{\Lambda_{4k}}[\Lambda_k\leftrightarrow\partial\Lambda_{2k}]\). Lemma~\ref{lem:fv}
with \(N=2k\) and \(A=\{\Lambda_k\leftrightarrow\partial\Lambda_{2k}\text{ inside }\Lambda_{2k}\}\) gives
\(v_k\le\varepsilon_k+v_{2k}\). A path from \(\Lambda_k\) to \(\partial\Lambda_{2k}\) crosses one of
the four rectangles \([-2k,-k]\times[-2k,2k],\dots\) in the short direction, so by
\ref{in:strip} and rotation invariance \(\varepsilon_k\le4(4k+1)^2p_{4k}^{1/4}\). At each
\(\Delta\in J'\subset D\), \(v_{2^ik}\to0\) as \(i\to\infty\) \ref{in:crit}. Hence for \(k\ge n_1\)
\[
  v_k\le\sum_{i\ge0}4(4\cdot2^ik+1)^2e^{-c_32^ik}\le c_4e^{-c_3k/2},
\]
uniformly on \(J'\), and \(\tau_\Delta(0,ne_1)\le v_{\lfloor n/2\rfloor}\). So \(m\ge c_3/4\) on \(J'\),
and \(\Delta_0\in\Du\).
\qed

\subsection{Status of Hypothesis \texorpdfstring{\Hyp}{(U)}}

\Hyp\ enters only Proposition~\ref{prop:Du}(d). Theorems~\ref{thm:tri}, \ref{thm:open},
\ref{thm:cont-free}, Corollary~\ref{cor:cont} and Propositions~\ref{prop:closed},
\ref{prop:N1}, \ref{prop:topD} are stated on \(\Du\) or need no uniformity, and \(\Du\) is open,
dense in \(D\) and contains \(\cT\) without \Hyp. What \Hyp\ buys is that the continuation of
Corollary~\ref{cor:cont} cannot stop at a point of \(D\setminus\Du\) before it reaches the end
of the first-order component. A point of \(D\setminus\Du\) would be a first-order point
\(\Delta_0\) with \(m(\Delta_0)>0\) and \(\liminf_{\Delta\to\Delta_0}m(\Delta)=0\): the mass of the free
state would jump up at \(\Delta_0\). An equivalent way to state what is needed, without
reference to strips, is

\begin{quote}
\textbf{(LB)} \(m\) is locally bounded away from zero on \(D\).
\end{quote}

(LB) is equivalent to \(\Du=D\) by definition, and Proposition~\ref{prop:Du}(d) shows
\Hyp\(\Rightarrow\)(LB).

\emph{Why no soft argument gives (LB).} The mass is only \emph{upper} semicontinuous
(Proposition~\ref{prop:Du}(a)); lower bounds on a decay rate need a finite-size criterion.
Monotonicity does not help: \(\varphi^0\) is increasing in \((\beta,\Delta)\) for the product
order and along the two compensated directions of \cite{pei-curve}, but the displacement
between two nearby critical points lies in neither comparison cone (discussion after
Proposition~\ref{prop:topD}). A naive block argument does not give a finite-size criterion for
exponential decay of the \emph{free} measure either: the recursion
\(v_k\le\varepsilon_k+v_{2k}\) is additive across scales. The strip densities of
Duminil-Copin and Tassion \cite{dct} are the device that fixes this.

\emph{Trace of the constant.} GKP prove their Lemma~6.4 \cite[pp.~35--36]{gkp} by adapting
\cite[Lemma~15]{dct}, with their Lemma~6.3 (proof omitted, adapting \cite[\S5.1]{dct}) and
Lemma~6.9 (a sketch of \cite[\S5.2]{dct}). We read \cite{dct} only to trace the constants;
no statement of this paper rests on it. The constants enter as follows.
\begin{itemize}
\item The RSW constant of \cite[Proposition~6.5]{gkp} is stated for every \((p,a)\in(0,1)^2\).
\item The threshold \(\delta\) of the (SubCrit) criterion is asserted uniformly in \(p,a,k\) in
the proof of \cite[Proposition~6.16]{gkp}; in \cite[Lemma~10]{dct} it depends only on the
lattice-animal constant. Corollary~11 of \cite{dct} needs this \(\delta\) on the box
\(\Lambda_{22k}\) rather than \(\Lambda_{4k}\); its uniformity comes from the same
animal-constant argument.
\item The dual-side (SupCrit) threshold also enters (through Lemma~6.3's second inequality
and the second bullet of \cite[Corollary~11]{dct}); GKP give it as ``a similar
consideration'' and do not state that it is uniform, and they note that the dual model is
not a dilute random-cluster measure \cite[p.~29]{gkp}.
\item The constant of \cite[Lemma~6.9]{gkp} comes from fixed thresholds and a fixed number of
iterations, and does not depend on \((p,a)\).
\item Finite-energy factors such as \((2r)^{-12kn+6n}\) in \cite[(6.10)]{gkp} depend on
\((p,a)\) but are raised to the power \(1/(k\alpha)\) with \(\alpha\to\infty\).
\item Small scales (RSW for small \(n\); \(n=1,2\) in \cite[Lemma~13]{dct}) bring in finite-energy
constants that are continuous in \((p,a)\). So the trace gives a \(C\) that is locally
bounded, not universal.
\item GKP write out only the second inequality of Lemma~6.4 and only the (PushDual) branch.
\Hyp\ concerns the first inequality, which goes by duality and the (PushPrimal) case
\cite[(5.24)]{dct}.
\end{itemize}
The consequence is asserted twice in the literature without detail: in the proof of
\cite[Proposition~6.16]{gkp}, last paragraph (a locally uniform \(\delta'\), on which
Theorem~1.4 (TriCrit) rests), and in \cite[\S6.3]{dct}, last bullet (a threshold that can be
taken continuous in the cluster weight). \textbf{The trace is not a line-by-line
verification}: GKP's proofs of Lemmas~6.3, 6.4 and 6.9 are sketches referring to \cite{dct},
and writing them out for the dilute model with explicit constants was not done. This is
why \Hyp\ is stated as a hypothesis.

\section{Proof of Proposition~\ref{prop:energy}}\label{app:energy}

Work in \(\Lambda_N\) with plus boundary condition. By \ref{in:es} (in the form
\cite[Corollary~2.13, (2.11)]{gkp}), \(\mu^+_{\Lambda_N}(\sigma_0)\) is at most the probability
that the occupied nn-cluster \(A\) of the origin in \(\Lambda_N\) contains a site adjacent to the
boundary; then \(|A|\ge N+1\). Fix a connected \(A\ni0\) with \(n\) sites. On
\(\{C^\occ_0=A\}\) the sites of \(\Lambda_N\setminus A\) adjacent to \(A\) are vacant, so the
weight is the weight of the configuration with \(A\) emptied, times \(e^{\Delta n}\), times a
factor at most
\[
  Z_A:=\sum_{\sigma_A\in\{\pm1\}^A}\exp\Big(\beta\sum_{xy\subset A}\sigma_x\sigma_y+\beta\sum_{x\in A}b_x\sigma_x\Big),
\]
\(b_x\) being the number of boundary neighbours of \(x\). So
\(\mu^+_{\Lambda_N}(C^\occ_0=A)\le e^{\Delta n}Z_A\). Let \(E=i+e\) be the number of terms in the
exponent (\(i\) edges inside \(A\), \(e\) edges from \(A\) to the boundary). Writing each term as
\(\beta\) minus \(2\beta\) times the indicator that it is unsatisfied, and noting that
\(\sigma_A\) is determined up to at most a global flip by its set of unsatisfied terms,
\(Z_A\le2e^{\beta E}(1+e^{-2\beta})^E=2(2\cosh\beta)^E\).

Counting the four edges at each site, \(2i+e+f=4n\), where \(f\) is the number of edges from
\(A\) to vacant sites of \(\Lambda_N\). So \(E=2n+(e-f)/2\). In a column that is not entirely
contained in \(A\), a site of \(A\) adjacent to the bottom boundary is followed, going up, by a
first exit from \(A\) through a vertical edge counted in \(f\), and likewise from the top going
down; the two exits are different edges. The same holds for rows. Hence \(e-f\le2c\), where
\(c\) is the number of rows and columns entirely contained in \(A\), and \(c\le2n/(2N+1)\). So
\(E\le2n(1+1/(2N+1))\).

The number of connected \(A\ni0\) with \(n\) sites is at most \(16^{n-1}\) (a depth-first
traversal of a spanning tree is a walk of \(2(n-1)\) steps). Therefore
\[
  \mu^+_{\Lambda_N}(\sigma_0)\le\sum_{n>N}16^{n-1}\cdot2\big[e^\Delta(2\cosh\beta)^{2+2/(2N+1)}\big]^n
  \longrightarrow0\qquad(N\to\infty).
\]
Since \(\mu^+_{\beta,\Delta}(\sigma_0)=\lim_N\mu^+_{\Lambda_N}(\sigma_0)\), it vanishes, and
\(\beta\le\bc(\Delta)\) by the definition of \(\bc\) and monotonicity in \(\beta\) \ref{in:crit}.
\qed

\paragraph*{Acknowledgment.} OpenAI Codex assisted in developing Theorem~\ref{thm:cont},
Proposition~\ref{prop:onescale} and Proposition~\ref{prop:ps}. Anthropic's Claude assisted in
developing the remaining results, in checking the proofs and in preparing the manuscript.

\end{document}